\documentclass[11pt,a4paper]{article}
\usepackage[left=28mm,right=28mm,top=25mm,bottom=26mm,headheight=15pt]{geometry}
\usepackage[T1]{fontenc}
\usepackage{lmodern,amsmath,amssymb,amsthm,booktabs,array,microtype}

\usepackage{tikz}
\usetikzlibrary{arrows.meta,calc}
\usepackage{fancyhdr}
\usepackage[hidelinks,bookmarksnumbered]{hyperref}
\newcommand{\ClassLine}{%
\noindent{\small\textit{Mathematics Subject Classification (2020).}
Primary 51M10. Secondary 05C05, 20E08, 68Q45.}}
\newcommand{\Credits}{%
\section*{Classification and contributions}
\noindent\emph{arXiv classes.} Primary math.MG (Metric Geometry).
Secondary math.CO (Combinatorics).

\smallskip\noindent\emph{Keywords.} Arithmetic expression geometry, Cayley tree,
betweenness, observable distinctions, hyperbolic geometry, parallel
transport, holonomy, state minimization.

\smallskip\noindent\emph{Contributor.} Mingli Yuan
(\href{https://orcid.org/0000-0002-6202-5671}{ORCID 0000-0002-6202-5671}).

\smallskip\noindent\emph{Contributions and AI use.}
Mingli Yuan developed the underlying Cayley model and proposed the
questions about the identity of a distinction across contexts, the
construction of future tests, the recovery of a common scale and the
role of a moving observer. In dialogue with Yuan, OpenAI's ChatGPT
and Codex developed the axioms, derivations, proofs, counterexamples,
figures and finite checks. The English text was primarily AI-generated.
The arguments are given in the paper and are independent of the finite
checks. No formal verification is claimed.}

\hypersetup{pdftitle={An Axiomatic Epistemology and the Cayley Model},
 pdfauthor={Mingli Yuan},pdfsubject={math.MG, math.CO. MSC2020 51M10, 05C05, 20E08, 68Q45},
 pdfkeywords={arithmetic expression geometry, Cayley tree, betweenness, observable distinctions, hyperbolic geometry, parallel transport, holonomy, state minimization}}
\definecolor{Ink}{HTML}{1E3747}
\definecolor{Sea}{HTML}{00685F}
\definecolor{Clay}{HTML}{A4421C}
\definecolor{Pale}{HTML}{E7F1EE}
\definecolor{Muted}{HTML}{546D7A}
\newtheorem{theorem}{Theorem}[section]
\newtheorem{lemma}[theorem]{Lemma}
\newtheorem{proposition}[theorem]{Proposition}
\newtheorem{corollary}[theorem]{Corollary}
\theoremstyle{definition}
\newtheorem{definition}[theorem]{Definition}
\newtheorem{example}[theorem]{Example}
\theoremstyle{remark}

\newcommand{\Q}{\mathbb Q}
\newcommand{\R}{\mathbb R}
\newcommand{\Z}{\mathbb Z}
\newcommand{\HH}{\mathcal H}
\newcommand{\F}{\mathcal F}
\newcommand{\T}{\mathcal T}
\newcommand{\Acal}{\mathcal A}
\newcommand{\OO}{\mathbf{1}}

\newcommand{\ba}{\bar A}
\newcommand{\bb}{\bar B}
\newcommand{\pair}[2]{\langle #1,#2\rangle}

\newcommand{\rank}{\operatorname{rank}}
\newcommand{\Span}{\operatorname{span}}
\newcommand{\im}{\operatorname{im}}
\newcommand{\arcosh}{\operatorname{arcosh}}
\newcommand{\sgn}{\operatorname{sgn}}
\newcommand{\para}[1]{\par\smallskip\noindent\textbf{#1}\enspace}

\newcommand{\hex}[2]{\href{https://hexagonmath.org/#1}{\textit{#2}}, Hexagon #1 (2026)}
\newcommand{\arx}[1]{\href{https://arxiv.org/abs/#1}{arXiv:#1}}
\renewcommand{\arraystretch}{1.12}

\title{\vspace{-1.5em}\LARGE An Axiomatic Epistemology and the Cayley Model\\[5pt]
  \large Witnesses, transport and the recovery of a common scale}
\author{Mingli Yuan}
\date{December 25, 2026}
\begin{document}
\maketitle
\begin{abstract}
What would let two observers recognize the same distinction after
changing position? We study histories on a tree through the questions
that remain available after a move. Suppose each minimal change of
question alters just one split in a separating family of local tests.
Then a regular branching tree with paired inverse directions must
have degree four.
On the resulting tree, two tests on sums of observations recover the
three-dimensional integral Cayley model without a dimension axiom.
One test matches transverse branches. The other asks whether a pair
of opposite steps retains the identity of its axis. A four-dimensional
model shows what the second test discards. We also give a reconstruction
from rational rank and a repeatable additive unit, and recover a
primitive scale on rational boundary rays. Finally we let the observer's
frame travel with the distinction. For an arrow and a frame carried around a circuit,
separate binary records determine the absolute values of the sum
and difference of their net circuit counts. One further bit can relate
the two records. With an orientation, every two distinct pairs can
be separated, although no finite report identifies a single pair
when the counts are unbounded.
\end{abstract}
\ClassLine
\section{What has to survive a change of observer?}\label{sec:intro}

Two observers stand at adjacent vertices of a four-regular tree.
At each vertex the four edges are paired into two axes.
Each observer can point to the first edge on the path to a distant vertex.
They agree on which side of their common edge that vertex lies.
They still have to decide which of the two branches transverse to that
edge at one end corresponds to a given transverse branch at the other.
A drawing that aligns the branches in advance can conceal the problem.

In arithmetic expression geometry, a history specifies how an object
was obtained. Its representation must support the operations and
questions that can follow. We call a trial on which two histories give
different answers a \emph{witness} to their distinction. This formulation
raises two questions. Which histories can safely be given the same
representation? What would count as reproducing a distinction after
the observer has moved? The two questions interact whenever a trial
combines several records.

Here is a small example. Move one step from a vertex in each of the
two opposite directions along an axis. Repeat on the other axis.
Counting the answers to the four branch questions tells the two pairs
apart. In the integral Cayley model the sums of the two pairs of
position vectors agree. Every subsequent linear reading of the sums
therefore agrees as well. A claim of fidelity has to specify which
procedure will be used.

This leads to a design problem. \emph{Given a class of motions and
a class of observations, how economically can we represent a history
while preserving every allowed future observation?} Choosing one
likely continuation would miss the point. Even the decision to
count answers before pooling samples can change which histories
remain interchangeable.

\subsection{Two reconstructions}
We use the term \emph{epistemology} for an explicit account of the
tests, the observations they license and the inferences they support.
Our principal object is the marked representation
\begin{equation}\label{eq:model}
 O=(1,0,0),\qquad
 A=\begin{pmatrix}3&8&0\\1&3&0\\0&0&1\end{pmatrix},\qquad
 U(H,X,Y)=(H,-Y,X),\qquad B=UAU^{-1}.
\end{equation}
Left multiplication acts on column vectors. The underlying group of
words is free on $A,B$. The form $H^2-8X^2-8Y^2$ and the hyperbolic
step $\arcosh 3$ will be recovered from the representation.

There are two distinct routes to \eqref{eq:model}. In the first we
put normalized real readings on the oriented edges of a four-regular
tree. The readings have prescribed signs and add when samples are
combined. A corner comparison matches the transverse branches.
If every linear comparison vanishing at a station also vanishes on
the sum of each opposite pair of neighbours, the affine span has
dimension three and we obtain \eqref{eq:model}
(Theorem~\ref{th:local}). A separate classification with uniform
calibration gives a family of four-dimensional counterexamples
(Theorem~\ref{th:four}). Its members give the same branch answers on
every individual world.

The second route starts with cancellable multisets and free reversible
histories. It measures rank by integer relations among finite records.
Under a cyclic symmetry and mutual preservation of two contrasts,
rank three forces four directions. A whole one-parameter family then
remains. We ask that some repeated operation generate a nonzero
additive unit which survives a common change of background.
This selects the matrix in \eqref{eq:model} and determines the possible
programs that supply the unit (Theorem~\ref{th:unit}). The two routes
have different hypotheses. Neither presupposes a Lorentz pairing.

\subsection{The role of the observer}
Sections~\ref{sec:walls} and \ref{sec:cube} recover a logical interval
and the local questions from edge witnesses. Section~\ref{sec:transport}
separates agreement from transport. After the two reconstructions,
Sections~\ref{sec:scale} and \ref{sec:reading} extract a common scale,
classify linear observations by their attainable ranges and interpret
an integer wall reading. Sections~\ref{sec:frame}--\ref{sec:return}
turn the same test back on the observer. They ask what a traveller
can detect if the instrument used to recognize a distinction has
itself travelled. Appendix~\ref{app:rank} collects alternative tests
for the rank and the number of directions. Appendix~\ref{app:cost}
gives exact query costs when a question is the unknown object.

\subsection{Relation to earlier work}
The truth-set geometry and the five local answers come from
\cite{logic,moving}. The marked tree, integral coordinates, recovery
from two wall readings and divisor parametrization were developed in
\cite{cayley,centers}. The ideal circle of the dyadic domain and its
relation to the Klein boundary are studied in \cite{ideal,cayley}.
We give the algebra needed here, and identify explicitly where the
global boundary result is used. Our aim is to determine which
observational assumptions recover this model and what information the
resulting identifications preserve.

Walls, convex cuts and embeddings in cubes have an established theory
\cite{nica,ovch}. We distinguish intervals of truth sets from shortest
paths in a graph of questions. Our path conventions follow the usual
description of transport by composition \cite{schreiber,gao}. The
last part uses only deterministic group actions. The reference-frame
and calibration problems in \cite{frames,gates} provide related
examples of the ambiguity of simultaneous transformations.

\section{What witnesses determine}\label{sec:walls}
\subsection{Future tests and two intervals}
A world is a possible state $x$ of a system $X$. A group $G$ acts
on $X$ by reversible motions. We specify an observer by the
questions available in a given frame and the procedures allowed
before a reading. Here each procedure applies a motion $g$ and
then asks an available binary question $q$. Write
\[
 \F=\{g^*q:q\text{ is available},\ g\in G\},\qquad
 (g^*q)(x)=q(gx).
\]
This equality expresses the duality of movement and observation.
A witness consists of a procedure and the two different answers it
gives. We identify tests with equal columns and worlds with equal
rows in the resulting table. The row quotient carries the action
because the tests are closed under pullback. Any record from which
all future answers can be recovered maps onto this quotient by
sending each attainable record to its row. This gives a smallest
state set up to bijection. The cost of implementing its answers
requires a separate choice of resources.

For worlds $a,b$ put $W(a,b)=\{f\in\F:f(a)\ne f(b)\}$. A world $b$
is \emph{between} $a$ and $c$ if it agrees with them whenever they
agree. Thus
\[
 b\in[a,c]\quad\Longleftrightarrow\quad W(a,b)\subseteq W(a,c)
 \quad\Longleftrightarrow\quad W(a,c)=W(a,b)\sqcup W(b,c).
\]
Transposition gives an interval of questions. Regarding a question
as its truth set, we have $h\in[p,q]$ precisely when
$p\cap q\subseteq h\subseteq p\cup q$. No weight on witnesses
occurs in either definition.

\begin{lemma}[Isolation]\label{lem:iso}
For distinct $a,b$, all separating tests induce the same unordered
bipartition if and only if every $z$ satisfies $a\in[b,z]$ or
$b\in[a,z]$.
\end{lemma}
\begin{proof}
Orient every separating column to read $0$ at $a$ and $1$ at $b$.
The first alternative says all these columns read $0$ at $z$,
and the second says all read $1$. Constancy across the columns at
every $z$ is precisely equality of the oriented columns.
\end{proof}

The lemma makes isolation intrinsic to the observed table, even
after a change of names or addition of duplicate columns. Enlarging
the permitted experiments can change the interval and the answer.

\subsection{The origin of implication}
Let $X$ be the vertex set of a tree $\T$. Deleting an edge $st$
produces two sides. Write $H_{st}$ for the side containing $t$, and
take all oriented sides as questions. The witnesses between two
vertices, after forgetting orientation, are exactly the edges of
their unique path. In particular the above interval is the vertex
path, and the pairs with no strict intermediate vertex are the edges.

At a chosen station $s$ represent $x$ by the proposition whose
truth set on the edge universe is $F_s(x)=E[s,x]$. Then
\[
 F_s(s)=\varnothing=\bot,\quad
 F_s(x)\Rightarrow F_s(y)\ \Longleftrightarrow\ x\in[s,y],\quad
 F_t(x)=F_s(t)\mathbin{\triangle} F_s(x).
\]
Here implication means inclusion and $\triangle$ denotes symmetric
difference. The meet is $F_s(m)$ for the median $m$ of $s,x,y$.
The number of counterexamples to implication is
\begin{equation}\label{eq:excess}
 |F_s(x)\setminus F_s(y)|=d_{\T}(x,m)
 =\tfrac12\big(d_{\T}(s,x)+d_{\T}(x,y)-d_{\T}(s,y)\big).
\end{equation}
Each equality follows by separating the three arms at $m$ as in
Figure~\ref{fig:interval}. It also holds with weighted edge counts.
With all edges equivalent under motion, an invariant length additive
along paths is fixed up to the length of one edge. This argument
determines a tree metric. It leaves the comparison of turns open.

\begin{figure}[htbp]\centering\begin{tikzpicture}[font=\small,>=Stealth]
\coordinate (s) at (0,0);
\coordinate (m) at (3.6,0);
\coordinate (x) at (6,1.35);
\coordinate (y) at (6,-1.35);
\draw[Sea,very thick] (s)--(m)--(y);
\draw[Clay,very thick] (m)--(x);
\foreach \a/\b in {s/m,m/x,m/y}
 \foreach \t in {.333,.667} \fill[Ink] ($(\a)!\t!(\b)$) circle(1.6pt);
\foreach \a/\dir in {s/left,m/below,x/right,y/right}
 \fill[Ink] (\a) circle (2.4pt) node[\dir=3pt] {$\a$};
\node[above,Sea] at (1.8,.04) {$F_s(x)\cap F_s(y)$};
\draw[thin,Muted] (7.15,-1.25)--(7.15,1.25);
\node[anchor=west,align=left,text=Ink] at (7.6,0) {
$F_s(x)\Rightarrow F_s(y)$\\[1pt]
\textcolor{Clay}{fails on three edges}\\[6pt]
$F_x(x)\Rightarrow F_x(y)$\\[1pt]
\textcolor{Sea}{holds on every edge}};
\end{tikzpicture}%
 \caption{The empty truth set moves with the station. At $s$, the edges
from $m$ to $x$ witness the failure of $F_s(x)\Rightarrow F_s(y)$.
Taking $x$ as the station makes $F_x(x)\Rightarrow F_x(y)$ true.}\label{fig:interval}\end{figure}

The first-edge answer at $z$ includes a separate answer for $x=z$.
For $x\ne y$, the stations distinguishing $x$ from $y$ by that
answer are exactly $[x,y]$. This recovers the same paths. Conversely,
suppose binary questions recover all the tree intervals. Both sides
of each nonconstant question are convex, since agreeing endpoints
force agreement on the path. Two convex complementary sets in a tree
are separated by a single edge. Separation of adjacent vertices
requires every such edge. This identifies the questions up to
complementation, repetition and constants. Allowing arbitrary new
questions, for example the singleton of an internal vertex, can
destroy an interval.

\section{When a change of question is itself observable}\label{sec:cube}
\subsection{Recovering the stations}
Let $\T$ be infinite and regular of degree $d\ge3$. In the set $\HH$
of its oriented sides join $p,q$ when their truth-set interval in
$\HH$ consists of just its endpoints. The resulting graph has exactly
the edges
\[
 H_{us}\supsetneq H_{sv}\qquad(u,v\text{ distinct neighbours of }s).
\]
Indeed, for nested sides any intervening edge on their path gives an
intermediate side, and these exhaust the possibilities. Incomparable
sides are disjoint or cover the tree. In the first case insert a
proper subbranch of either, and in the second take complements.
Identifying complementary pairs now gives the line graph of $\T$.
Its maximal cliques are the stars since a tree has no triangles.
Thus questions, their intervals and complementation recover the
stations and which stations are adjacent.

At $s$ put $O_i=H_{sv_i}$ and $I_i=H_{v_i s}$ for the neighbours
$v_i$. The local graph is the crown graph $K_{d,d}$ with a perfect
matching deleted. Its edges are $O_i I_j$ for $i\ne j$. For three
distinct indices the path $O_1,I_2,O_3$ is shortest, yet evaluation
at $s$ yields $0,1,0$. Graph intervals here differ from the original
truth-set intervals. To ask for a binary judgement on questions
that respects shortest paths is to add a condition.

\begin{theorem}[Local isolation]\label{th:cube}
The following conditions on a star are equivalent.
\begin{enumerate}
\item A separating family of binary judgements on its questions
changes just one unordered split on each graph edge.
\item Some nonconstant binary judgement avoids $010$ and $101$
on every two-step path without immediate reversal.
\item There is a separating family in which each judgement stays
constant along every shortest path with agreeing endpoints.
\item $d=3$ or $d=4$.
\end{enumerate}
In particular a fixed-point-free pairing into inverse directions
selects $d=4$ under any of these conditions.
\end{theorem}
\begin{proof}
Under the first condition, changing the same split twice in two
steps would return every answer to its initial value. Separation
excludes this. The third condition implies the second because the
graph is bipartite. For the second, choose an edge with
$h(O_i)=0,h(I_j)=1$, reversing polarity if necessary. Every
$k\notin\{i,j\}$ has $h(O_k)=1$ and $h(I_k)=0$. Three such indices
$k,l,m$ would give $101$ on $O_k,I_l,O_m$.

For $d=3$ use the three unit words of length three on the $O_i$
and their complements on the $I_i$. This embeds the six-cycle
isometrically. For $d=4$ use the four odd-parity words of length
three and their complements (Figure~\ref{fig:cube}). Adjacency is
exactly Hamming distance one, and all eight words occur. In both
cases a shortest path changes each differing bit once.
\end{proof}

\begin{figure}[htbp]\centering\begin{tikzpicture}[font=\small]
\coordinate (v0) at (0,0);\coordinate (v1) at (1.2,.88);
\coordinate (v2) at (0,2.35);\coordinate (v3) at (1.2,3.23);
\coordinate (v4) at (3.3,0);\coordinate (v5) at (4.5,.88);
\coordinate (v6) at (3.3,2.35);\coordinate (v7) at (4.5,3.23);
\draw[Muted,densely dashed] (v0)--(v1)--(v3) (v1)--(v5);
\draw[Ink,thick] (v0)--(v2)--(v6)--(v4)--cycle
 (v2)--(v3)--(v7)--(v6) (v4)--(v5)--(v7);
\foreach \i/\lab/\pos in {0/000/left,3/011/above,5/101/right,6/110/below left}
{\draw[Clay,very thick,fill=white] (v\i) circle(2.65pt)
 node[\pos=2.5pt,Clay] {$\lab$};}
\foreach \i/\lab/\pos in {1/001/below right,2/010/left,4/100/below,7/111/above}
{\fill[Sea] (v\i) circle (3pt) node[\pos=2.5pt,Sea] {$\lab$};}
\node[anchor=west] at (6.2,1.61) {
\begin{tabular}{@{}ccc@{}}\toprule
Step & \textcolor{Sea}{Outgoing $O_i$} & \textcolor{Clay}{Incoming $I_i$}\\\midrule
$A$ & $111$ & $000$\\
$B$ & $100$ & $011$\\
$\ba$ & $001$ & $110$\\
$\bb$ & $010$ & $101$\\\bottomrule
\end{tabular}};
\end{tikzpicture}%
 \caption{The eight local questions. A filled vertex is outgoing.
The two questions on one tree edge are antipodal. Removing a bit
identifies the endpoints of an edge of the cube.}\label{fig:cube}\end{figure}

\para{The three splits.}
For $d=4$ the calculation in the proof also forces $h(I_i)=1$
and $h(O_j)=0$, by using the edge $O_k I_l$ on the remaining two
indices. Thus all nonconstant judgements satisfying the two-step
condition select two outgoing questions and take complementary
values on incoming ones. Up to negation their truth sets on
departures in cyclic order $A,B,\ba,\bb$ are
\[
 \mathsf P=\{A,B\},\qquad \mathsf Q=\{A,\bb\},\qquad
 \mathsf R=\{A,\ba\}.
\]
Inversion negates the first two answers and preserves the last.
The first two realize all four combinations. A quarter-turn acts by
$(p,q)\mapsto(q,1-p)$. On departures, $\mathsf R$ records $p=q$.
For a hidden world at $s$ there is no first edge, so three existential
questions about its departure all return zero. This fifth answer
in \cite{moving} has a different domain from the code $000$ for
$I_A$ in the figure.

\subsection{Realizing a judgement by samples}
For a binary question $q$ define
\begin{equation}\label{eq:corner}
 h_{s;x,y}(q)=q(x)+q(y)-q(s).
\end{equation}
This takes only binary values for every available $q$ if and only
if $s\in[x,y]$. The only violations occur when the two endpoints
agree and the middle disagrees. Under betweenness the changed
columns relative to $s$ form the disjoint union $W(s,x)\sqcup
W(s,y)$. This gives a construction before any linear representation
is chosen. With $x,y$ in two distinct branches the construction
realizes each of the six signed judgements by varying the branches.
No single world lies in both branches. Moreover,
$h_{gs;gx,gy}(q)=h_{s;x,y}(g^*q)$. The exact costs when the question
is hidden are proved in Appendix~\ref{app:cost}.

\begin{proposition}[Failure of global isolation]\label{prop:glue}
A binary judgement on the full question graph of a four-regular
tree avoiding $010$ and $101$ along all shortest two-step paths
is constant.
\end{proposition}
\begin{proof}
At a nonconstant star every vertex has one neighbour with a
different answer, and antipodes differ. The next star shares an
antipodal pair, hence is nonconstant too. At a shared vertex $q$
take one changing neighbour from each star. The two neighbours
come from disjoint tree edges, so the path through $q$ is shortest
and changes twice. This is impossible. Constants agree on overlaps.
\end{proof}
We can still require a nonconstant judgement at each star and
agreement on overlaps. Orient each edge $st$ from $s$ towards $t$
when the judgement of $H_{st}$ is one. Such assignments are exactly
the orientations with two edges in and two out at every station.
An answer can therefore be consistent even when its continuation
is undetermined.

\section{Agreement and transport}\label{sec:transport}
\subsection{A test for the identity of a distinction}
Suppose that at $s$ a set $D_s$ of distinctions is separated by
a set $\F_s$ of tests with common answer alphabet $E$. Write
$\rho_s(d)=(f(d))_{f\in\F_s}$. A change of background can carry an
identification of procedures $\tau_{st}:\F_t\to\F_s$, assumed
bijective, with the reverse change its inverse.

\begin{proposition}[When transport exists]\label{prop:profile}
A bijection $P_{st}:D_s\to D_t$ preserving the answers to all
translated tests exists precisely when
\[
 \rho_t(D_t)=\{u\circ\tau_{st}:u\in\rho_s(D_s)\}.
\]
It is unique for that translation. Along a path the transports
compose in the order of travel and the tests pull back in reverse.
\end{proposition}
\begin{proof}
The required equation is $\rho_t(P_{st}d)=\rho_s(d)\circ\tau_{st}$.
Injectivity, equality of the two images and bijectivity of the
translation give existence and uniqueness in both directions.
Successive substitution proves the composition rule.
\end{proof}

A system of such edge maps is a connection. For a connected graph
let $K$ be the image of loops at $s$ acting on $D_s$, the holonomy
group. After identifying a destination with $s$ along one reference
path, the possible arrivals of $d$ form $Kd$. Route independence
for $d$ means $Kd=\{d\}$. A test insensitive to the route factors
through the orbit set, whereas a particular distinction survives
all loops precisely when it is fixed. With separating tests, storing
the outcome of a loop requires $|Kd|$ possible states for known $d$.
If $d$ is to be supplied later, it requires $|K|$ states, since
distinct permutations differ on some input. A tree has unique reduced
paths, but still admits more than one choice of connection.

\subsection{Counting the choices on a tree}
Take $D_s$ to be the six judgements above. Across an edge the two
stars share $q,\neg q$. A matching commuting with negation and
preserving the shared answers permutes the three unsigned splits.
For each split the polarity is then forced. This gives six matchings.
Respecting the class $\mathsf R$ picked out by inversion leaves
two. Reflection of the transverse branches interchanges them while
preserving the information on the shared edge.

\begin{proposition}\label{prop:cover}
On a subtree of $m$ stations there are $6\cdot3^{m-1}$ consistent
assignments and six parallel assignments for any fixed connection.
Exactly $3^{m-1}$ connections suffice to cover all consistent
assignments and this is optimal. Only $2+4\cdot2^{m-1}$ assignments
can be parallel if all matchings preserve the axis class.
\end{proposition}
\begin{proof}
At the root choose any of six values. On entering a new station
there are three extensions, or one with a fixed matching. Division
gives the lower bound. Number the unsigned splits at either end of
each edge modulo three. The three cyclic shifts send each given
split to each target exactly once. Independent shifts on edges
partition the assignments as required. With the axis class preserved,
its two root choices extend uniquely. Each of the four other root
choices admits two extensions per edge.
\end{proof}

We next give a procedure for matching the branches. It compares
sums of observations of several worlds. The change of experimental
language is essential, because even a perfect record of which side
of a wall contains each world leaves the six choices just counted.

\section{Reconstruction from local comparisons}\label{sec:local}
\subsection{The experiment}
Fix a four-regular tree with opposite edges paired at every station.
We have no cyclic order or embedding yet. Give each oriented edge
$st$ a real reading $f_{st}$ on worlds, with
\[
 f_{ts}=-f_{st},\qquad f_{st}(s)=1,\quad f_{st}(t)=-1,\qquad
 f_{st}(w)<0\ \Longleftrightarrow\ w\in H_{st}.
\]
The other side has strictly positive readings. These are additional
calibration assumptions. Form the profile $P_w=(f_{st}(w))_{st}$
over all edges, identifying $f_{st}$ also with the coordinate
functional. A batch of samples is read by addition. Comparisons
are finite real linear combinations of readings. Set
\[
 V=\Span_{\R}\{P_x-P_y:x,y\in\T\},\qquad d_{su}=P_u-P_s.
\]
The dimension of $V$ is the affine dimension of the profiles. It
may initially be infinite. For a change of station $s\to t$ write
$D=d_{st}$. Two differences $v,w$ agree on all comparisons
$\ell$ with $\ell(D)=0$ exactly when $v-w\in\R D$. Indeed, replace
each coordinate $f$ by $f-f(D)f_{st}/f_{st}(D)$ and use separation
by coordinates. This test removes just the effect of the step.

A neighbour $u$ of $s$ is transverse to $st$ if it lies on the other
axis. Subtracting the station once more from the recipe in
\eqref{eq:corner} gives a contrast
\[
 Z_s(t,u)=P_t+P_u-2P_s.
\]
We ask whether the same two contrasts can be made at the other end
(Figure~\ref{fig:matching}).
The two conditions below are equalities on all future readings.
\begin{align}
 \{Z_s(t,u):u\text{ transverse}\}
  &=\{Z_t(s,v):v\text{ transverse}\},\tag{C}\label{eq:C}\\
 P_{s_A}+P_{s_{\ba}}&=P_{s_B}+P_{s_{\bb}}.\tag{E}\label{eq:E}
\end{align}
Here $s_i$ is the neighbour labelled $i$ in any temporary naming of
the opposite pairs. Condition \eqref{eq:C} applies to every edge and
\eqref{eq:E} to every station. The first tests reproducibility, the
second tests which information about an axis can be discarded.

\begin{lemma}[Matching and calibration]\label{lem:cal}
Under \eqref{eq:C} the transverse pairing is unique. Its matched
neighbours $u,v$ satisfy
\begin{equation}\label{eq:match}
 P_u+3P_t=P_v+3P_s,\qquad d_{tv}=d_{su}+2D,\qquad f_{st}(P_u)=3.
\end{equation}
In particular the paired steps agree modulo $\R D$.
\end{lemma}
\begin{proof}
Distinct worlds have distinct profiles by the edge signs. Equality
of the sets therefore pairs the branches uniquely, and rearrangement
gives the first two equalities. Start $x_{-1}=u,x_0=s,x_1=t,x_2=v$.
Iterate the matching in both directions. Each new corner has the
same contrast $Z$, so the second difference is constant and
\[
 P_{x_n}=P_s+\tfrac n2(P_t-P_u)+\tfrac{n^2}{2}Z
 \qquad(n\in\Z).
\]
The path never reverses. Its two tails give opposite signs for
$f_{st}$, hence the quadratic coefficient in that reading vanishes.
Now $f_{st}(D)=-2$ gives $f_{st}(d_{su})=2$ as asserted. Along
the entire path $f_{st}(P_{x_n})=1-2n$.
\end{proof}

\begin{figure}[htbp]\centering\begin{tikzpicture}[font=\small,>=Stealth]
\draw[Muted,thick] (-1.6,0)--(0,0) (4,0)--(5.6,0);
\draw[Ink,very thick,->] (0,0)--node[above]{$D$} (4,0);
\draw[Sea,very thick] (0,0)--(0,1.22) (4,0)--(4,1.22);
\draw[Clay,very thick] (0,0)--(0,-1.22) (4,0)--(4,-1.22);
\foreach \x/\lab/\up/\dn in {0/s/u/u',4/t/v/v'}{
 \fill[Ink] (\x,0)circle(2.5pt) node[below right=3pt]{$\lab$};
 \fill[Sea] (\x,1.22) circle(2.35pt) node[above=2pt]{$\up$};
 \fill[Clay] (\x,-1.22) circle(2.35pt) node[below=2pt]{$\dn$};}
\foreach \x in {-1.6,5.6} \fill[Muted] (\x,0) circle(1.8pt);
\draw[Sea,thick,densely dotted] (0,1.22)--(4,1.22);
\draw[Clay,thick,densely dotted] (0,-1.22)--(4,-1.22);
\node[Sea,anchor=west] at (6.2,.69) {$P_u+3P_t=P_v+3P_s$};
\node[Clay,anchor=west] at (6.2,-.69) {$P_{u'}+3P_t=P_{v'}+3P_s$};
\end{tikzpicture}%
 \caption{The labels $v,v'$ are assigned by comparing two batches of
four positive samples each. The dotted links show the resulting
matching. Neither link is an edge of the tree.}\label{fig:matching}\end{figure}

\subsection{From a matched corner to a frame}
Put $d_i=d_{s s_i}$, $f_i=f_{s s_i}$ at $s$ and
$a_i=f_i(d_{\bar i})>-1$. The four columns of increments read
\begin{equation}\label{eq:matrixM}
 M_s=(f_i(d_j))_{ij}=
 \begin{pmatrix}
 -2&2&a_A&2\\ 2&-2&2&a_B\\
 a_{\ba}&2&-2&2\\2&a_{\bb}&2&-2
 \end{pmatrix}
 \qquad (A,B,\ba,\bb).
\end{equation}
The first principal minor of order three is
$2(a_A+2)(a_{\ba}+2)>0$. Relabelling gives independence of any
three increments. This already supplies a dimension lower bound.

\begin{theorem}[Local reconstruction]\label{th:local}
With normalized signed readings satisfying \eqref{eq:C},
condition \eqref{eq:E} is equivalent to the following cancellation
test. Every comparison zero at $s$ sums to zero on the two
neighbours of each opposite pair at $s$, at every station.
Under these conditions $\dim V=3$. The marked profile system is
\eqref{eq:model} up to the initial choice of frame. Its invariant
symmetric form is unique up to scale. Normalizing the base vector to
square one gives
\begin{equation}\label{eq:form}
 \pair{p}{q}=H_p H_q-8X_pX_q-8Y_pY_q.
\end{equation}
\end{theorem}
\begin{proof}
Assume \eqref{eq:E}. Put $C_s=d_A+d_{\ba}=d_B+d_{\bb}$.
Summing the transverse equations in \eqref{eq:match} gives
$C_t=C_s+4D$. The point $b=P_s-C_s/4$ is independent of $s$.
At $s$ each $f_i(C_s)=4$ by taking the transverse pair. Every
coordinate of $b$ is thus zero. We have proved
\begin{equation}\label{eq:six}
 P_{s_i}+P_{s_{\bar i}}=6P_s.
\end{equation}
This implies cancellation. Conversely let $W$ denote a pair sum
and $g$ a transverse wall reading at $s$. Then $g(W)=6$ and
$g(P_s)=1$. Applying cancellation to $f-f(P_s)g$ gives
$f(W)=6f(P_s)$ for every coordinate $f$, proving \eqref{eq:E}.

Write $X_s=(d_A-d_{\ba})/2$, $Y_s=(d_B-d_{\bb})/2$. The four
increments are $2P_s\pm X_s,2P_s\pm Y_s$, so
$(P_s,X_s,Y_s)$ is independent by \eqref{eq:matrixM}. Carry the
labels across the edge to $t=s_A$ by naming the return $\ba$, its
opposite $A$, and the transverse branches by the matching. Then
\[
 P_t=3P_s+X_s,\qquad X_t=2P_t+D=8P_s+3X_s,\qquad Y_t=Y_s.
\]
These columns give $A$ in \eqref{eq:model}. Swapping and reversing
axes gives $B,A^{-1},B^{-1}$. On a tree the frame propagates
without ambiguity once the initial names have been chosen. Its span
is fixed, contains every profile, and equals $V$. The four rows
of readings at the initial station are $H\mp4X,H\mp4Y$, as
evaluation on the basis shows. This recovers the calibration too.

Direct substitution verifies \eqref{eq:form}. For any invariant
symmetric form, the fixed $Y$-axis of $A$ is orthogonal to
$\im(A-I)$, the $H,X$ plane. Applying the same argument to $B$
forces diagonality. The squares of $AO,BO$ then fix both remaining
diagonal entries relative to that of $O$.
\end{proof}

The renaming $U$ can now be made at the initial station. It need
not have been a physically available motion. Along $A$, the shared
question $O_A$ becomes $I_{\ba}$. The pair $\{A,B\}$ corresponds
to $\{\ba,B\}$ at the far end. Taking the complement to preserve
the shared answer sends $\mathsf P$ to $\mathsf Q$. In the same
way $\mathsf Q$ goes to $\mathsf P$ and $\mathsf R$ to
$\neg\mathsf R$. Crossing the transverse matching instead would
fix the names of the first two. The extra comparison in
\eqref{eq:C} is what decides this ambiguity.

\section{What the opposite pair can remember}\label{sec:counter}
Retain \eqref{eq:C} and remove \eqref{eq:E}. For a classification
we now add two assumptions. Across a step $i$ the new forward
increment $d'_i$ agrees with the old backward increment $d_{\bar i}$
modulo $\R d_i$. Also all $a_i$ in \eqref{eq:matrixM} have one
common value $a$, at every station. Neither assumption was needed
in Theorem~\ref{th:local}.

\begin{theorem}[Uniform calibration]\label{th:four}
Under these assumptions the possible parameters are exactly $a\ge2$.
Four readings at one station determine all future linear readings.
The affine dimension is three when $a=6$ and four otherwise.
Condition \eqref{eq:E} holds exactly at $a=6$.
\end{theorem}
\begin{proof}
Evaluate $d'_i=d_{\bar i}+\lambda d_i$ with $f_i$. Reversal gives
$-a=a-2\lambda$. Hence, for $j\ne i,\bar i$,
\begin{equation}\label{eq:increments}
 d'_{\bar i}=-d_i,\qquad d'_i=d_{\bar i}+a d_i,\qquad
 d'_j=d_j+2d_i.
\end{equation}
The four increments have the same span at each station, equal to
$V$ by connectedness. Write $M$ for the uniform matrix
\eqref{eq:matrixM} and $\mathbf r_s$ for the column of the four
readings at $s$. Define
\begin{equation}\label{eq:Li}
 (L_i r)_i=-r_{\bar i},\qquad
 (L_i r)_{\bar i}=r_i+a r_{\bar i},\qquad
 (L_i r)_j=r_j+2r_{\bar i}\quad(j\ne i,\bar i).
\end{equation}
Then $L_i L_{\bar i}=I$ and $L_i M L_i^{\mathsf T}=M$ by
multiplication. At $t=s_i$ we claim
$\mathbf r_t=L_{\bar i}\mathbf r_s$ on every profile. Both sides
on $P_t$ give $\OO=(1,1,1,1)^{\mathsf T}$ since
$L_{\bar i}(\OO+Me_i)=\OO$. On the four new increments the right
side gives $L_{\bar i} M L_{\bar i}^{\mathsf T}$ by
\eqref{eq:increments}, which equals the required $M$. This proves
the claim on $P_t+V$ even if the increments are dependent.

Consequently a difference vanishing at one station vanishes on
all readings. Thus $\dim V=\rank M$. The constant
column, the alternating column $(1,-1,1,-1)^{\mathsf T}$ and the
two opposite differences $e_i-e_{\bar i}$ have eigenvalues
$a+2,a-6,-a-2,-a-2$, respectively. Only the alternating column
can disappear since $a>-1$. It encodes precisely \eqref{eq:E}.

Along a straight ray the negative of the initial $i$-reading
is $u_n=-(L_i^n\OO)_i$. Thus $u_0=-1,u_1=1$ and
$u_{n+2}=a u_{n+1}-u_n$. For $-1<a<2$ put $a=2\cos\theta$,
$0<\theta<\pi$. Then
$u_n=\sin((n-\tfrac12)\theta)/\sin(\theta/2)$ is nonpositive
at the first crossing of $\pi$, contradicting the branch sign.

For existence take the tree of reduced words and put
$\mathbf r_s(P_w)=L_{s^{-1}w}\OO$, multiplying matrices in word
order. Reversing an edge reverses the sign of its reading by
\eqref{eq:Li}. A nonempty reduced word has one negative coordinate
at its first letter and all other coordinates exceed its magnitude.
Indeed when prepending $i$ without cancellation the old
$r_{\bar i}=c$ is positive. The new $i$-entry is $-c$, and the
others add at least $2c$ to entries greater than $-c$. This also
starts the induction from $\OO$. Finally, writing $m_j=Me_j$,
\[
 L_i m_{\bar i}=-m_i,\qquad L_i m_i=m_{\bar i}+a m_i,\qquad
 L_i m_j=m_j+2m_i\quad(j\ne i,\bar i).
\]
Multiplying by arbitrary changes of station verifies
\eqref{eq:increments} on full profiles, including \eqref{eq:C}.
This realizes every indicated parameter.
\end{proof}

\begin{example}[The same answers on individuals]
At $a=4$ the opposite pair on the $A$-axis and the one on the
$B$-axis differ by $(-2,2,-2,2)^{\mathsf T}$ at the root. At
$a=6$ they agree everywhere. No sequence of first-direction and
presence tests on individual worlds can tell the systems apart.
Conversely, at $a=6$ counting binary answers to $O_A$ on the two
pairs gives one and zero. Reading a sign after addition and adding
binary answers implement different experiments.
\end{example}

There is even an invariant null contrast in the four-dimensional
examples. For $a\ne6$ the form
\[
 B_a(r,r')=\tfrac{a+2}{4}r^{\mathsf T}M^{-1}r'
\]
has $B_a(\OO,\OO)=1$ and is invariant by the matrix identity above.
Its signature is $(1,3)$ below six and $(2,2)$ above six. If
$\sigma_i$ swaps $i,\bar i$ then $L_i=(I+m_i e_i^{\mathsf T})\sigma_i$,
where the first factor is reflection in $m_i^\perp$. This is a
reflection representation of the kind discussed in \cite{fu}.
For the cyclic permutation $U$ of coordinates carrying $e_A$ to
$e_B$, $m_A+m_B$ is nonzero, null and fixed by $L_AU$.
The existence of a repeatable null contrast alone cannot select
dimension three.

\section{A reconstruction from finite batches}\label{sec:rational}
We now start again with a different economy requirement. We count
independent records using relations that can be written with finitely
many copies of samples. This separates the roles of counting,
symmetry and the repeatability of a unit.

\subsection{The meaning of rational rank}
Let $\sim$ be equivalence of finite multisets under all permitted
future batch tests. Require invariance under motions and, for all
multisets $C,D,E$ and positive integers $b$, require
\begin{equation}\label{eq:cong}
 C\sim D\ \Longleftrightarrow\ C+E\sim D+E
 \ \Longleftrightarrow\ bC\sim bD.
\end{equation}
Thus addition descends, common references can be cancelled and
uniform repetition reflects equality. Truncation can violate these
assumptions. Retain all singleton distinctions.

For a batch $C$ let $P_C$ denote its additive record.
The quotient monoid embeds in its group of differences, which is
torsion-free by repetition. Tensor this group with $\Q$ to obtain
$V_{\Q}$, denoting singleton images again by $P_x$. Equivalently
divide the free rational space on worlds by the span of equivalent
batch differences. Clearing denominators and using
\eqref{eq:cong} shows that no new batch equalities are introduced.
Motions act linearly. The two differences $P_D-P_C$ and $P_F-P_E$
are identical exactly when $D+E\sim F+C$. A future test separating
these cross-sums is a witness to a difference of differences.

Dependence means a nontrivial integer balance between positive
batches. This requires the ability to repeat and count. It does
not require an instrument that reports fractions. If one keeps all
binary wall counts, the total is the sum of complementary counts,
and subtraction of the outgoing counts at $s$ yields the
multiplicity at $s$. These counts recover the entire multiset and
have infinite rank on an infinite tree. Choosing a smaller set of
batch experiments is substantive.

\subsection{Histories and a lower bound}
Take free reduced histories on $r\ge2$ generators. Let $n=2r$
and use letters $L_i$ indexed modulo $n$, cyclically permuted by
an automorphism $U$. The inverse pairing commutes with this cycle,
so $L_{i+r}=L_i^{-1}$. Let $o$ be the empty history. Motions are
left translations and $U$. A world is located relative to $s$ by
the first letter of $s^{-1}x$, or the answer \emph{here} for $x=s$.
These answers at all stations must be recoverable.

Freeness admits a sufficient test on an action. Suppose disjoint
regions $C_i$ exclude $o$ and
$L_i(X\setminus C_{i+r})\subseteq C_i$. Induction puts each
nonempty reduced word applied to $o$ in the region of its first
letter. Applying an inverse word to a proposed equality shows that
different reduced histories are distinct. In general histories
can satisfy extra relations.

\begin{lemma}\label{lem:lower}
The space $V_0$ spanned over $\Q$ by $P_x-P_y$ has dimension at
least three.
\end{lemma}
\begin{proof}
On $V_0$ the order of $U$ is $n$ because it cycles distinct
neighbour differences from $o$. In at most two dimensions a
finite-order operator of order $n\ge4$ must have a conjugate pair
of primitive $n$th roots as eigenvalues. Thus $U^r=-I$ there.
On the affine hull the half-turn at $s$ is consequently
$R_s(p)=2P_s-p$. The products $R_sR_o$ are translations and commute.
Yet $R_{L_i o}R_o=L_i^2$ as motions. For letters $A,B$ on distinct
axes the histories $A^2B^2o$ and $B^2A^2o$ have different first
letters, a contradiction.
\end{proof}

\para{Mutual preservation.}
For $D_i=P_{L_i o}-P_{L_{i+r}o}$ assume that for some $j\ne0,r$
\begin{equation}\label{eq:mutual}
 L_0D_j=D_j,\qquad L_jD_0=D_0.
\end{equation}
Each contrast can be made after moving in the other direction.
Compare this with \eqref{eq:C}, which asks for equality of two
entire sets of corners.

\begin{proposition}[Direction count]\label{prop:rank}
If $\dim_{\Q}V_{\Q}=3$ and \eqref{eq:mutual} holds, then $n=4$.
\end{proposition}
\begin{proof}
Write $O=P_o\ne0$. Otherwise transitivity collapses the singletons.
The line $\Q O$ fixed by $U$ has a $U$-invariant complementary plane
obtained by averaging. On that plane $U$ is a rotation in an
invariant inner product with eigenvalues $\zeta,\zeta^{-1}$ of
order $n$. Write $P_{L_0o}=kO+v$ with $v$ in the plane. Then
$P_{L_ro}=kO-v$ and $D_i=2U^iv$. By \eqref{eq:mutual} $L_0$
fixes both $U^jv$ and $U^{-j}v$. If independent, they force
$L_0$ to fix the plane pointwise. Then
$O=L_0(kO-v)=k^2O+(k-1)v$, giving $k=1$. All generators now
preserve the affine plane through $O$, contrary to
Lemma~\ref{lem:lower}.

Thus $U^{2j}v$ is collinear with $v$. Since $2j\ne0\bmod n$,
the rotation must send $v$ to $-v$. The two axes are a quarter-turn
apart and $4\mid n$. The plane trace $\zeta+\zeta^{-1}$ is a
rational algebraic integer strictly between $-2$ and $2$, so the
possible orders are $3,4,6$. This leaves four.
\end{proof}

\subsection{The parameter left by minimal rank}
Assume in addition that the branch tests are signs of linear
functionals, normalized to one at $O$ and cyclically related by $U$.
The sign is negative exactly in the branch, with no ties on
singletons. All other stations use pullback. We write $A=L_0$,
$B=L_1$ and $P_w=P_{wo}$ for word labels.

\begin{theorem}[Rank-three family]\label{th:k}
Under these batch, history, symmetry, rank, mutual preservation and
sign assumptions there is a basis in which $O,U$ are as in
\eqref{eq:model} and
\begin{equation}\label{eq:k}
 A_k(H,X,Y)=(kH+(k^2-1)X,H+kX,Y),\qquad
 B_k=UA_kU^{-1},\quad k\in\Q,\quad k\ge3 .
\end{equation}
Every such $k$ occurs. The unique invariant quadratic form
normalized at $O$ is $Q_k=H^2-(k^2-1)(X^2+Y^2)$.
\end{theorem}
\begin{proof}
Take the basis $(O,v,Uv)$ from Proposition~\ref{prop:rank}. The
height $H$ is the mean of the four branch readings by cyclic
averaging. Opposite readings sum to $2H$, and at least one
opposite pair is positive on each world. Thus $H>0$ and $k>0$.
We have $AO=kO+v$, $A(kO-v)=O$ and $A(Uv)=Uv$ by mutual
preservation. These equalities give \eqref{eq:k}. A
$U$-invariant normalized form has the shape
$H^2+b(X^2+Y^2)$, so $Q_k(AO)=1$ determines $b$, and substitution
proves invariance.

For $k=1$ height is constant, violating Lemma~\ref{lem:lower}.
For $0<k<1$, $H(A^mO)=\cos(m\arccos k)$ eventually takes a
nonpositive value. If $1<k<3$, $T=A_kU$ has characteristic
polynomial
\[
 (t-1)\big(t^2-(k-1)t+1\big).
\]
The three roots are distinct and of modulus one. Positive powers
of $T$ return arbitrarily close to $I$ by circle recurrence.
Yet $T^m o$ starts with $A$ for every $m>0$. The continuous
$A$-reading cannot be negative there and positive at $O$.

Conversely the matrices for $k\ge3$ preserve the positive sheet
$Q_k=1$. Use the canonical probes
\[
 a_A=H-(k+1)X,\quad a_B=H-(k+1)Y,\quad
 a_{\ba}=H+(k+1)X,\quad a_{\bb}=H+(k+1)Y.
\]
Two nonpositive probes would give
$(k^2-1)(X^2+Y^2)\ge2(k-1)H^2/(k+1)\ge H^2$.
Since $a_A(A_kp)=-a_{\ba}(p)$, induction by prepending letters
gives the required strict signs. Motion to any other station gives
the same proof. The probes span the dual, the opposite contrasts
are mutually preserved, and addition of vectors realizes
\eqref{eq:cong}. Even with just signs and ties on batches,
repetition of a nonzero discrepancy can amplify it past one,
and copies of $O$ or a neighbour supply unit offsets. Thus a
difference of readings can be witnessed.
\end{proof}

The theorem fixes the motions. At this stage the displayed probes
give one realization. Section~\ref{sec:reading} will establish
uniqueness of the normalized probes at $k=3$. Two equally small
realizations can permit incompatible identifications. Indeed,
$P_{AB}-P_{\ba B}=k(P_A-P_{\ba})$.
Imposing both the $k=3$ and $k=4$ batch equalities in one
cancellative quotient would identify $P_A$ with $P_{\ba}$.
Minimal rank therefore allows incompatible choices of batch tests.

\section{A reproducible additive unit}\label{sec:unit}
The motion group is
$\Gamma_4=F_2\rtimes\langle U\rangle$ with $U$ of order four.
Equivalently $\Gamma_4=C_2*C_4$ with generators $J=AU^2$ and $U$.
Indeed $J^2=1$. Conversely in the free product set $A=JU^2$,
$B=UAU^{-1}$. Conjugating $A$ twice by $U$ gives $A^{-1}$ and
conjugating $B$ twice gives $B^{-1}$. These assignments give
inverse homomorphisms. Worlds are the orbit of $o$ with stabilizer
$\langle U\rangle$. A motion is determined by its action on a
single directed edge, since no nonidentity element fixing its
initial vertex fixes its chosen direction.

\begin{definition}
A program $g\in\Gamma_4$ supplies an \emph{additive unit} if for
some equal-size batch difference $D$ and finitely many integers
$c_j$, the contrast
\[
 Z_n=\sum_{j=0}^b c_j g^{n+j}D
\]
is the same nonzero vector for every $n\ge0$ and is unchanged by
adding the same arbitrary background difference to all entries of
the window.
\end{definition}

The condition is selective. Repeated doubling reproduces a ratio
exactly. Every fixed additive combination of a doubling sequence
also doubles, so no such sequence yields a nonzero constant by
this procedure. A logarithm would change the operation on batches.
Figure~\ref{fig:growth} compares two exactly reproducible sequences
in the same model.

\begin{lemma}\label{lem:chain}
In the rank-three family a program supplies a unit if and only if
\begin{equation}\label{eq:chain}
 \im(g-I)\cap\ker(g-I)\ne\{0\}.
\end{equation}
Every vector in this intersection is null for $Q_k$.
\end{lemma}
\begin{proof}
Background independence says $\sum c_j=0$, so the polynomial
$\sum c_j t^j$ is divisible by $t-1$. Constancy gives $gZ_0=Z_0$.
Conversely write $Z=(g-I)F$ for a nonzero rational fixed vector
in the image. Since $V_0=V_{\Q}$ by Lemma~\ref{lem:lower}, clearing
denominators turns a multiple of $F$ into an equal-size batch
difference. Consecutive subtraction gives the unit. Invariance makes
the image of $g-I$ orthogonal to the fixed space, proving nullity.
\end{proof}

\begin{theorem}[Selection of the step and the turns]\label{th:unit}
In Theorem~\ref{th:k} a program supplying an additive unit exists
if and only if $k=3$. Then the programs are exactly the conjugates
of nonzero powers of $AU$ or $AU^{-1}$.
\end{theorem}
\begin{proof}
A nontrivial chain at eigenvalue one and determinant one in
dimension three imply $(g-I)^3=0$. Powers have at most quadratic
growth. The fourth power $g^4$ is a nonidentity word translation.
Indeed a nonidentity unipotent matrix has infinite order. Cyclic
reduction gives the translation axis as the bi-infinite repetition
of a reduced period. The commuting motion $g$ preserves this
axis and translates along it. We may start on the axis and align
its first edge by conjugation.

Read a long segment by prepending letters from the far end,
rotating the current first direction to $A$. In these coordinates
each step has the form $A_k U^j$, $j=0,1,-1$. Reversing the
reading order preserves the occurrence of straight steps and
changes of turning sense. For a word starting in $A$ the canonical
probes and $Q_k=1$ give
\[
 X>H/(k+1),\qquad |Y|<\frac{H}{k+1}\sqrt{\frac{2}{k-1}} .
\]
For a straight step $H'=kH+(k^2-1)X$. For a turn we have
$H'=kH-j(k^2-1)Y$ and $Y'=jX$. Thus
$H'/H>k-\sqrt{2(k-1)}$. For $k>3$ this uniform lower bound
exceeds one, forcing exponential growth along powers, a
contradiction.

At $k=3$ every step still increases height. A straight step more
than triples it, and so does the second of two successive turns
of opposite signs, since then $-jY>0$. A single such event per
period gives exponential growth. The axis therefore turns the
same way throughout. A translation along it, after aligning a
directed edge, agrees there with a power of $AU$ or $AU^{-1}$.
Agreement on that edge determines the motion.

Conversely for $T=AU$ at $k=3$,
\[
 (T-I)^3=0,\qquad (T-I)^2O=Z=(4,1,1).
\]
The other turn reverses the last coordinate. For a nonzero power
$r$ the second difference is multiplied by $r^2$. This verifies
\eqref{eq:chain} also for all conjugates.
\end{proof}

\begin{figure}[htbp]\centering\begin{tikzpicture}[font=\small,x=1.82cm,y=1.36cm]
\foreach \y/\lab in {0/1,1/10,2/100,3/1000}{
 \draw[Muted!35] (0,\y)--(4.08,\y);
 \node[anchor=east,Muted] at (-.06,\y) {$\lab$};}
\draw[Muted] (0,3.05)--(0,0)--(4.1,0);
\foreach \x in {0,...,4} \node[below=3pt] at (\x,0) {$\x$};
\node[below] at (2,-.42) {Repetitions};
\draw[Clay,thick] (0,0)--(1,.47712)--(2,1.23045)--(3,1.99564)--(4,2.76118);
\draw[Sea,thick,dashed] (0,0)--(1,.47712)--(2,.95424)--(3,1.27875)--(4,1.51851);
\foreach \x/\y/\lab in {2/1.23045/17,3/1.99564/99,4/2.76118/577}
 \fill[Clay] (\x,\y) node[above left=1pt,fill=white,inner sep=1pt] {$\lab$} ++(-.034,-.046) rectangle ++(.068,.092);
\foreach \x/\y/\lab in {2/.95424/9,3/1.27875/19,4/1.51851/33}
 \fill[Sea] (\x,\y) circle(2pt) node[below=3pt,fill=white,inner sep=1pt] {$\lab$};
\foreach \x/\y/\lab in {0/0/,1/.47712/3}
 \fill[Ink] (\x,\y) circle(2pt) node[above left] {$\lab$};
\node[Clay,anchor=west] at (4.19,2.76118) {Straight $A$};
\node[Sea,anchor=west] at (4.19,1.51851) {Turn $AU$};
\end{tikzpicture}%
 \caption{Heights at successive repetitions from the root.
The straight program obeys $H_{n+2}+H_n=6H_{n+1}$.
The turning program has constant second difference four.
The vertical scale is logarithmic in both cases.}\label{fig:growth}\end{figure}

\para{Where the two routes meet.}
In the rank-three family the contrast associated to
$\mathsf P$ is $Z_k=P_A+P_B-2O=(2k-2,1,1)$. Direct calculation gives
\[
 Q_k(Z_k)=2(k-1)(k-3),\quad (A_kU-I)Z_k=(k-3)(P_A-O),
 \quad a_A(Z_k)=a_B(Z_k)=k-3.
\]
It becomes null, fixed and tied on both probes precisely at three.
The corner condition of Section~\ref{sec:local} tests a particular
recipe everywhere. Theorem~\ref{th:unit} allows any finite recipe
after rank and transverse preservation have been specified. The
turns emerge from the latter hypotheses. For example, replacing
the last coordinate of $A_k$ by $-Y$ and rotating to obtain $B_k$
preserves first-letter signs but reverses the transverse contrast.
At three, the alternating program $g=AB$ in this modified system
has $(g-I)^2O=(16,4,-4)$ fixed by $g$. This explains why the
transverse convention matters.

\section{A common scale at infinity}\label{sec:scale}
We fix \eqref{eq:model} for the rest of the paper, write
$Q(p)=\pair{p}{p}$, and use the sample lattice
$\Lambda=\sum_x\Z P_x=\Z^3$. Indeed $O,P_A,P_B$ are a unimodular
basis. A ray is the set of positive multiples of a nonzero vector.
The future null rays $Q=0,H>0$ constitute the Klein circle. A
rational ray contains a nonzero lattice vector.

\begin{theorem}[Calibration]\label{th:scale}
For $T=AU$ and $Z=(4,1,1)$ the second difference on a world $x$ is
\begin{equation}\label{eq:cal}
 (T-I)^2P_x=\nu(x)Z,\qquad
 \nu(x)=H_x-2X_x-2Y_x=\pair{P_x}{Z}/4\in\Z_{>0}.
\end{equation}
The minimum one is attained exactly on the translation axis of
$T$. Every rational ray $\xi$ is produced by a conjugate of a basic
turn. It has a unique positive primitive generator $Z_\xi$ in the
sample lattice, with
\[
 Z_{h\xi}=hZ_\xi,\qquad
 \min_x\pair{P_x}{Z_\xi}=4\qquad(h\in\Gamma_4).
\]
No equivariant choice of nonzero representatives exists on the
whole real circle.
\end{theorem}
\begin{proof}
Matrix multiplication gives \eqref{eq:cal}. The unit equation
implies $H>2|X+Y|$, so the integral factor is positive. If
$\nu=1$, substituting $H=1+2(X+Y)$ gives $X+Y=(X-Y)^2$.
With $n=X-Y$ we obtain
\begin{equation}\label{eq:axis}
 P_x=\left(1+2n^2,\frac{n(n+1)}2,\frac{n(n-1)}2\right)
      =T^n O.
\end{equation}
The last equality follows from $(T-I)^3=0$ for all $n\in\Z$.
Conversely every such point has $\nu=1$. The vertices form the
axis since successive steps turn without backtracking, and
singleton profiles separate them. Reversing the procedure gives
the same second difference because $TZ=Z$.

Take a positive primitive lattice vector $(h,x,y)$ on a null ray.
If $|x|,|y|\le h/4$, the null equation forces equality in both
bounds, so the vector is $(4,\pm1,\pm1)$. Otherwise rotate to
$x>h/4$ and apply $A^{-1}$. The new height $3h-8x$ is strictly
between zero and $h$. Descent ends at a rotation of $Z$. Integral
unimodular changes preserve primitivity, giving the orbit statement,
equivariance and the minimum. Finally $A$ fixes the real ray of
$(1,1/\sqrt8,0)$ but multiplies each representative by $3+\sqrt8$.
\end{proof}

On the axis the successive differences have the form $D_0+nZ$.
A background-independent integral recipe gives
$(\sum j c_j)Z$. These outputs fill exactly $\Z Z$.
Primitivity chooses a positive generator. Two motions aligning
the same two rational rays carry their primitive generators to
each other independently of the chosen alignment. There is no
nonzero vector fixed simultaneously by $U$ and $A$.

\begin{corollary}[A test with four orientations]\label{cor:four}
Let $g$ be a conjugate of a basic turn raised to a nonzero power
$r$, with associated ray $\xi$. Put
$\nu_\xi(s)=\pair{P_s}{Z_\xi}/4$, and let $U_s$ be the
quarter-turn at $s$. Then
\begin{equation}\label{eq:16}
 \sum_{j=0}^3 U_s^j(g-I)^2 P_s
   =16r^2\nu_\xi(s)^2P_s .
\end{equation}
\end{corollary}
\begin{proof}
Conjugation of \eqref{eq:cal} and the binomial expansion give
$(g-I)^2P_s=r^2\nu_\xi(s)Z_\xi$.
At the root the sum over four rotations removes the transverse
coordinates. At $s$ it is $p\mapsto4\pair{P_s}{p}P_s$, giving
\eqref{eq:16}.
\end{proof}

How can an observer verify the coefficient? Make a batch of rounds
zero and two and another with round one twice. Combine four
rotations of each about $s$. The results are positive multiples
of $P_s$. Add copies of the neighbour with wall reading $-1$ to
each batch until a tie occurs. The difference of the two counts
is the coefficient. This uses an observable tie on sums and
terminates by integrality. Starting on the axis, a basic turn gives the minimum 16 and
its square gives 64. Using $T$ starting at $\ba o$ gives 400, since
$\nu(\ba o)=5$. The procedure specifies what two observers can
actually compare when neither is given coordinates.

\section{What the pairing measures}\label{sec:reading}
\subsection{Three kinds of response}
For a station $s$ let $h_s(x)=\pair{P_s}{P_x}>0$. This is
height after transporting $s$ to the root, the mean of its four
normalized branch readings. For a nonzero functional $q$ define
$m_s(q),M_s(q)$ as the infimum and supremum over all worlds of
$q(P_x)/h_s(x)$. Denote its representing vector by $q^\sharp$,
so $q(p)=\pair{q^\sharp}{p}$.

\begin{proposition}\label{prop:range}
The product $m_s(q)M_s(q)=Q(q^\sharp)$ is independent of $s$.
A timelike functional keeps one sign uniformly away from zero
after normalization. A null functional keeps a strict sign but
approaches zero. A spacelike functional takes both signs.
\end{proposition}
\begin{proof}
At the root the points $(X/H,Y/H)$ are inside the circle
$8(x^2+y^2)=1$. Their closure contains every rational boundary
point by \eqref{eq:axis} and Theorem~\ref{th:scale}. Rational
points are dense by the change $(x,y)\mapsto(2(x+y),2(y-x))$
to the unit circle and rational parametrization there. Thus for
$q=aH+bX+cY$ the extremes are
$a\mp\sqrt{(b^2+c^2)/8}$. Their product is the claimed square,
and strict interiority gives the sign assertions. Transporting
$s$ to the root preserves the square.
\end{proof}

For instance $\pair{P_{T^n o}}{Z}=4$ throughout the axis, while
the normalized value $4/(1+2n^2)$ tends to zero. A finite list of
positive readings cannot certify a uniform margin. The three
terms in the proposition classify responses. They impose no
physical time interpretation.

\subsection{Worlds, walls and the circle}
For the oriented edge $e=(x,y)$ set $N_e=(P_y-P_x)/2$. Then
$Q(N_e)=-1$ and the wall reading is $\pair{N_e}{p}$, as one
checks at $e=(o,Ao)$ and transports. Reversal negates the normal.
The evaluation identity is
$\pair{N_e}{gP_x}=\pair{g^{-1}N_e}{P_x}$.
The world belongs to the positive unit sheet. The observer has a
station and a frame, and the selected question has a spacelike
normal. The forward cone is self-dual under the pairing, since
nonnegativity on all boundary rays is exactly the closed forward
cone condition in Proposition~\ref{prop:range}.

\begin{figure}[htbp]\centering\begin{tikzpicture}[font=\small,scale=2.47]
\fill[Pale] (0,0) circle (1);
\draw[Sea,thick] (0,0) circle(1);
\draw[Muted,densely dashed] (-.96,0)--(1.4142,0);
\draw[Muted,dotted,thick] (.7071,.7071)--(1.4142,0)--(.7071,-.7071);
\draw[Clay,very thick] (.7071,.7071)--(.7071,-.7071);
\fill[Ink] (0,0) circle(.032) node[below left]{$O$};
\fill[Ink] (.94281,0) circle(.032) node[below right=1pt]{$P_A$};
\fill[Clay] (1.4142,0) circle(.032) node[right=3pt]{$[N_A]$};
\foreach \y/\p/\q in {.7071/above right/+,-.7071/below right/-}
 \fill[Sea] (.7071,\y) circle(.032) node[\p=1pt] {$[Z_{\q}]$};
\node[anchor=west,Ink,align=left] at (2.15,.65) {Station $O$\\[-1pt] \textcolor{Muted}{$(0,0)$}};
\node[anchor=west,Clay,align=left] at (2.15,0) {Wall $H-4X=0$\\[-1pt] \textcolor{Muted}{$x=1/\sqrt{2}$}};
\node[anchor=west,Sea,align=left] at (2.15,-.65) {Ideal endpoints\\[-1pt] \textcolor{Muted}{$(1,\pm1)/\sqrt{2}$}};
\end{tikzpicture}%
 \caption{Klein coordinates $(\sqrt8X/H,\sqrt8Y/H)$. The pole
of the $A$ question is exterior. Its polar chord separates $O$
from $P_A$. The two endpoints provide independent calibrations.
The dotted lines are tangents.}\label{fig:polar}\end{figure}

Write $Z_\pm=(4,1,\pm1)$ and $N_A=N_{(o,Ao)}$. As $n$ tends to
opposite infinities in \eqref{eq:axis}, the two tails lie on
different sides of the $A$ wall yet have the same projective
limit $[Z_+]$. Hence any linear reading with the correct signs
vanishes on $Z_+$. Using $AU^{-1}$ gives the second zero $Z_-$.
These two zeros and value one at $O$ uniquely specify $H-4X$.
Thus at $k=3$ the sign requirements themselves recover the
normalized linear wall. The three reconstructions
\begin{equation}\label{eq:polar}
 N_A=(Z_++Z_-)/4-O,\qquad Z_+=2(N_A+N_B),\qquad
 O=\tfrac1{16}\sum_{j=0}^3 U^j Z_+
\end{equation}
express the relations among a station, its questions and the
limiting directions in Figure~\ref{fig:polar}. Each follows by substitution.

A nonreversing continuation of an oriented edge has three choices.
Unfolding them from one edge gives a rooted ternary tree. The full
set of unoriented walls under incidence has degree six, with four
forming a clique at each station. This distinction matters when
speaking of a dual model. The exterior poles encode questions
about the original worlds.

\para{Three boundaries.}
An end of the tree retains every finite prefix. The two periodic
ends of $T^4=AB\ba\bb$ and its inverse are separated by a branch
question, yet their normalized readings have the same limit
$q(Z_+)/4$ for every linear $q$. In the dyadic Cayley domain the
ends mark a Cantor subset of the prime-end circle. The global
identification in \cite{ideal,cayley} collapses each closed
complementary gap to a point to obtain the marked Klein circle.
The calculation here explains the two limits for one gap and its
translates. It uses the cited result for the global quotient.
Euclidean landing in the original domain is a separate map.

\subsection{The cost of a relative change}
If changes are measured by the logarithm of a ratio of heights,
the smallest bound valid at every station is
\begin{equation}\label{eq:dist}
 \sup_s\left|\log\frac{h_s(x)}{h_s(y)}\right|
   =\arcosh\pair{P_x}{P_y}.
\end{equation}
Indeed use orthonormal Lorentz coordinates in which
$p=P_x=(1,0,0)$ and $q=P_y=(\cosh r,\sinh r,0)$. For a station
$(h,u,v)$ the ratio in the reverse order is
$\cosh r-(u/h)\sinh r\in[e^{-r},e^r]$. Starting at $p_0=p,p_1=q$,
extend by actual station half-turns
$p_{j+1}=2\pair{p_j}{p_{j-1}}p_j-p_{j-1}$.
Then $p_j=(\cosh jr,\sinh jr,0)$, so the ratio tends to $e^{-r}$.
This proves the bound including equality of the supremum.
The natural logarithm gives curvature $-1$ units and step
$\arcosh 3$. The tree length of \eqref{eq:excess} answers a
different cost question.

\subsection{The arithmetic of one wall}
The following inverse calculation from \cite{cayley,centers}
acquires an operational meaning through calibration. Let
\[
 m=H-4X,\qquad u=H-2X-2Y,\qquad v=H-2X+2Y .
\]
The odd integer $m$ is signed by the side and counted in unit
samples needed for a tie. The positive integers $u,v$ are the
two factors $\nu_\xi$ at the ends of this wall. The two tests
in \eqref{eq:16} with basic programs return $16u^2,16v^2$.
Direct expansion gives $2uv-m^2=Q(P)=1$.

\begin{proposition}[Residual ambiguity]\label{prop:div}
For an odd integer $m$, the compatible worlds are parametrized
by positive divisors $u$ of $M=(m^2+1)/2$. Put $v=M/u$. Then
\begin{equation}\label{eq:inv}
 H=u+v-m,\qquad X=(u+v-2m)/4,\qquad Y=(v-u)/4.
\end{equation}
One adjacent reading $b=H-4Y$ resolves the ambiguity.
\end{proposition}
\begin{proof}
$M$ is odd. At each prime divisor $p$, $m$ has order four modulo
$p$ since $m^2\equiv-1$. Thus $p\equiv1\bmod4$, and both factors
are one modulo four. Formula \eqref{eq:inv} gives integers with
$H>0$ by $u+v\ge2\sqrt M>|m|$ and $Q=1$. Every such point is
in the orbit. Indeed if $|X|,|Y|\le H/4$, oddness of $H$ gives
$|X|,|Y|\le(H-1)/4$, forcing $1\ge 2H-1$ and $H=1$. Otherwise
rotate and reduce the positive height as in
Theorem~\ref{th:scale}. Uniqueness follows from separation of
worlds and the linear inversion. Finally $u=(m+b)/2$.
\end{proof}

For $m=3$ the possibilities $(u,v)=(1,5),(5,1)$ give $Bo,\bb o$.
Both take three opposite samples to balance. The adjacent question
returns $-1,7$, respectively. Reversing the first question would
return $-3$ in both cases. Exchange of the two endpoints fixes
exactly $Y=0$, where $m^2-2u^2=-1$. The descent now stays on the
$A$-axis, giving precisely $A^n o$. For $m=7$ the three pairs
$(1,25),(5,5),(25,1)$ include one such fixed point.
The factorization records exactly how much one experiment has
left undetermined.

\section{Taking the observer on the journey}\label{sec:frame}
\subsection{Two rules for recognizing the same arrow}
Extend the set of stations for this experiment to the continuous
sheet $Q=1,H>0$. Regard a distinction at $p$ as an arrow
$v\in p^\perp$. We seek its reproduction $w\in q^\perp$ at a
different station $q$, with $c=\pair{p}{q}>1$. There are two
natural ways to select the comparisons to be kept.

\begin{proposition}\label{prop:compare}
Agreement of $\ell(w)$ and $\ell(v)$ for all linear comparisons
with $\ell(p)=\ell(q)$ gives the first map below. Agreement for
all comparisons with $\ell(p)+\ell(q)=0$ gives the second.
\begin{equation}\label{eq:trans}
 J_{pq}v=v+\frac{\pair{v}{q}}{c-1}(q-p),\qquad
 \Pi_{pq}v=v-\frac{\pair{v}{q}}{1+c}(p+q).
\end{equation}
Both maps are isometries with inverse obtained by swapping $p,q$.
The second is Levi-Civita parallel transport along the geodesic.
\end{proposition}
\begin{proof}
The two annihilators force $w-v$ to be a multiple of $q-p$ or
$p+q$, respectively. Tangency at $q$ fixes the multiple. Both
maps fix the common transverse space. On $q-cp$ they give
$x_1=p-cq$ and $x_2=cq-p$, respectively, of the same norm.
For $u=(q-cp)/\sqrt{c^2-1}$ the geodesic
$\gamma(t)=\cosh(t)p+\sinh(t)u$ reaches $q$ at $t=\arcosh c$.
Its acceleration is normal, and the terminal unit tangent is
$x_2/\sqrt{c^2-1}$. Constant transverse vectors are parallel
as well. This proves the assertion, also giving the formula in
\cite[Prop.~2.4]{ahn} with our sign convention.
\end{proof}

At $p=O,q=P_A$, $v=(0,x,y)$ the results are $(-8x,-3x,y)$ and
$(8x,3x,y)$. The comparisons $Y,H-2X,H-4X$ suffice.
$Y$ is common to both rules, $H-2X$ agrees at the two stations,
and $H-4X$ ties on their sum. Each is a linear combination of
the four wall readings. For the fixed boundary vector $Z_\pm$,
its two tangent projections $Z_\pm-4p,Z_\pm-4q$ differ by
$-4(q-p)$. Reproducing these projections uses $J_{pq}$.
Continuing a forward tangent along the route uses $\Pi_{pq}$.
The choice of what is to be reproduced decides the rule.

\subsection{Returning to the same station}
On a tree with a single reversible map on each edge, every finite
loop reduces to the identity. To see a change on return we specify
two additional experimental resources. Let $p=O,q=P_A,r=P_B$.
Add the direct geodesic from $q$ to $r$, and allow a return along
one branch with the other comparison rule (Figure~\ref{fig:returns}).
In the $(X,Y)$ plane
at $p$ the two results are
\begin{equation}\label{eq:RS}
 R=\Pi_{rp}\Pi_{qr}\Pi_{pq}
   =\tfrac15\begin{pmatrix}3&4\\-4&3\end{pmatrix},
 \qquad S=J_{rp}\Pi_{pr}
   =\begin{pmatrix}1&0\\0&-1\end{pmatrix}.
\end{equation}
Indeed the three pairings are $3,9,3$ and the first product
sends the coordinate vectors to $(3,-4)/5,(4,3)/5$.
Also $\Pi_{pr}(0,x,y)=(8y,x,3y)$, giving the second matrix.
Using the other axis gives $-S$. In particular $SRS=R^{-1}$.
With only oriented geodesic returns all actions on this tangent
plane are rotations and commute.

\begin{figure}[htbp]\centering\begin{tikzpicture}[font=\small,>=Stealth]
\node[Ink,anchor=west] at (-.45,3.08) {\textbf{A}\quad One geodesic circuit};
\node[Ink,anchor=west] at (6.03,3.08) {\textbf{B}\quad A change of rule};
\coordinate (p) at (0,0);\coordinate (q) at (3.7,0);
\coordinate (r) at (0,2.05);
\draw[Sea,very thick,->,shorten >=3pt] (p)--node[below]{$\Pi_{pq}$}(q);
\draw[Clay,very thick,dashed,->,shorten >=3pt] (q)--node[above right]{$\Pi_{qr}$}(r);
\draw[Sea,very thick,->,shorten >=3pt] (r)--node[left]{$\Pi_{rp}$}(p);
\foreach \x/\dir in {p/below left,q/right,r/above}
 \fill[Ink] (\x) circle(2pt) node[\dir]{$\x$};
\draw[Muted!45] (5.25,-.51)--(5.25,3.27);
\draw[Sea,very thick,->,shorten >=3pt] (7.4,0) to[bend left=29] node[left]{$\Pi_{pr}$}(7.4,2.05);
\draw[Clay,very thick,->,shorten >=3pt] (7.4,2.05) to[bend left=29] node[right]{$J_{rp}$}(7.4,0);
\fill[Ink] (7.4,0)circle(2pt)node[below]{$p$};
\fill[Ink] (7.4,2.05)circle(2pt)node[above]{$r$};
\begin{scope}[shift={(11,1.03)}]
\draw[Muted!65] (-1.22,0)--(1.22,0);
\draw[Ink,very thick,->] (0,0)--(1,.86) node[right]{$v$};
\draw[Clay,very thick,->] (0,0)--(1,-.86) node[right]{$Sv$};
\end{scope}
\end{tikzpicture}%
 \caption{Two returns to the same station. The dashed leg of the
triangle adds a route missing from the tree. On the right the
outward and return legs use different rules on the same edge.
The horizontal separation of those legs is schematic.}\label{fig:returns}\end{figure}

\subsection{A moving distinction and a moving reference}
Suppose the arrow has undergone $a$ and its reading frame $b$ in
a group $G$ acting faithfully on a set $D$. Allow all preparations
$d\in D$, separating readouts $f$ and independently reproducible
operations $L\in\Acal\subseteq D^D$ including $I$. Each trial
starts from the same pair of histories and reads
\begin{equation}\label{eq:frame}
 f(b^{-1}La d).
\end{equation}
Here $a,b$ denote actions of the histories. Distinct procedures can induce the same action.

\begin{theorem}[What escapes detection]\label{th:central}
Two pairs give every answer alike exactly when
$(a',b')=(ha,hb)$ for an $h$ in the common centralizer
$C_G(\Acal)=\{h\in G:hL=Lh\text{ for all }L\in\Acal\}$.
For finite $G$ and all pairs attainable, the minimum number of
report states is $|G|^2/|C_G(\Acal)|$.
\end{theorem}
\begin{proof}
Separation and full preparation imply equality of the maps
$b^{-1}La$ and $(b')^{-1}La'$ for every $L$. With $L=I$ this
gives $a'a^{-1}=b'b^{-1}=h$. Substitution gives the centralizer
condition and its converse. The simultaneous left action is free,
so each class contains $|C_G(\Acal)|$ pairs.
\end{proof}

If the procedure also moves by $h$, then
$(hb)^{-1}(hLh^{-1})(ha)=b^{-1}La$ identically. More generally a
device with its own history $c$ implements $cLc^{-1}$, and the
result depends on $c^{-1}b,c^{-1}a$. Attribution therefore needs a
specified reproducible operation. Adaptive questioning cannot
undo an equality holding at every trial.

For example the eight symmetries of a square act faithfully on
the six signed judgements, viewed as two-element sets of vertices.
A vertex is the intersection of its two incident sides. Let $U,V$
act on indices by $i\mapsto i+1$ and $i\mapsto-i$ modulo four,
and let $P$ reset to $\{0,1\}$. The successive centralizers are
the full group, the rotations, the identity and half-turn together,
and finally just the identity, since the half-turn changes the reset.
\begin{center}\small
\begin{tabular}{@{}lrrrr@{}}\toprule
Available beyond $I$ & None & $U$ & $U,V$ & $U,V,P$\\\midrule
Undetectable common changes & 8&4&2&1\\
Minimum report states & 8&16&32&64\\\bottomrule
\end{tabular}
\end{center}
The next experiment fixes one initial direction and uses only a
binary comparison. The necessity part of Theorem~\ref{th:central}
used richer preparations and readouts, so a separate analysis is
needed.

\section{What can be learned after returning?}\label{sec:return}
\subsection{Two records of a common journey}
Prepare an arrow and the positive axis of its frame along the
same branch $e_X$. Carry them separately around the triangle of
\eqref{eq:RS} a signed net $n,m\in\Z$ times. This model records
net circuits only. The traveller can read the sign of the arrow's
first component in the carried frame. Let
\[
 \cos\theta=3/5,\qquad \sin\theta=4/5,\qquad
 b(t)=\sgn\cos(t\theta),\qquad u=n-m,\quad v=n+m .
\]
The matrix $R$ rotates by $-\theta$. On a fresh copy of the same
returned state, send only the arrow around $k$ more times.
Either read it directly or insert the same branch operation
$S_*=\pm S$ before reading it. The two readings are
\[
 \begin{array}{ll}
 R^{-m}R^kR^n e_X=R^{u+k}e_X &\longmapsto b(u+k),\\
 R^{-m}S_*R^kR^n e_X=\pm R^{-(v+k)}e_X
     &\longmapsto \pm b(v+k).
 \end{array}
\]
The second operation reverses the arrow's sense of rotation and
leaves the frame alone. This is why a sum appears beside a
difference. In either family let
\[
 C_t(k)=b(t)b(t+k),\qquad W_t(k)=C_t(k)C_t(-k)
 \quad(t=u,v).
\]
The first compares with the answer at zero extra circuits. The
second compares the two senses directly. Both remove the arbitrary
polarity of $S_*$. All comparisons require restoration or repeated
preparation of the returned state.

For an unchanged pair, taking $k=\pm1$ after inserting $S$ gives
projections $3/5,3/5$. If both have made one circuit, the direct
relative reading is unchanged, but the second family gives
$-117/125,3/5$. Thus $W_v(1)$ witnesses the common journey.
Now compare $(1,0)$ with $(0,1)$. They have the same $v$ and
opposite $u$. Since $W_t=W_{-t}$, even both entire $W$ records
fail to locate which object moved. The product $C_u(1)C_v(1)$
is $+1$ in the first case and $-1$ in the second. It compares
two experiments made with the same choice of sense.

\subsection{Three observation languages}
Fix $L\ge1$. A \emph{separate} report keeps both $W$ lists for
$1\le k\le L$. A \emph{joint} report keeps the two tables
$C_t(\pm k)$ up to simultaneous interchange of all positive and
negative columns. An \emph{oriented} report retains the named
columns. In a joint report one can use the same sense twice
without naming it. We count states needed to answer any later
query about a completed report. The counts $n,m$ have no prior bound. Figure~\ref{fig:reports} shows
the first few cases.

\begin{lemma}[Thresholds]\label{lem:threshold}
The angle $\theta/\pi$ is irrational. Write $z_t=\tan(t\theta)$
and $r_k=|\cot(k\theta)|$ for $k\ge1$. Then
\begin{equation}\label{eq:threshold}
 C_t(\pm k)=\sgn(\cos k\theta\mp z_t\sin k\theta),\qquad
 W_t(k)=\sgn(r_k^2-z_t^2).
\end{equation}
The thresholds are positive, distinct and dense in $(0,\infty)$.
No equality occurs. Even indices $t$ suffice for density of $z_t$
in $\R$.
\end{lemma}
\begin{proof}
If $\theta/\pi$ were rational, $2\cos\theta=6/5$ would be the
sum of a root of unity and its inverse, hence a rational algebraic
integer. Thus $\cos(t\theta)\ne0$ for integer $t$, and the
addition formulas give \eqref{eq:threshold}. Equal thresholds for
distinct $k,j$ would give $(k\pm j)\theta\in\pi\Z$. The even
multiples are dense modulo $\pi$ since among $N+1$ successive
multiples of $2\theta$ two are within $\pi/N$ modulo $\pi$.
Iterating their nonzero difference in one sense goes around the
circle with arbitrarily small gaps. This proves both density claims.
\end{proof}

\begin{theorem}[The cost of relating two reports]\label{th:reports}
The minimal numbers of report states are
\[
 N_{\rm sep}=(L+1)^2,\qquad N_{\rm joint}=(L+1)^2+L^2,\qquad
 N_{\rm or}=(2L+1)^2 .
\]
Given a separate report, one further bit is necessary and
sufficient for the joint report when each list contains a negative
answer. Otherwise no further bit is needed.
\end{theorem}
\begin{proof}
One list locates $|z_t|$ among $L+1$ intervals. In the innermost
interval both $C_t(\pm k)$ equal $\sgn\cos k\theta$ for all $k$.
In each other interval the remaining choice is the sign of $z_t$.
Where $W_t(k)=-1$ the positive column is
$-\sgn(z_t\sin k\theta)$ and the other is its negative. Thus a
single oriented table has $2L+1$ possibilities.

Let $k_*$ minimize $r_k$ in the window. If both lists have a
negative entry they both have one at $k_*$. Their relative sign
is then exactly
\begin{equation}\label{eq:bit}
 C_u(k_*)C_v(k_*)=\sgn(z_u z_v).
\end{equation}
This survives simultaneous reversal. Swapping $n,m$ reverses only
$u$ and changes this bit without changing either separate list.
If only one table has a sign choice, simultaneous reversal removes
that choice. This proves the bit claim.

All interval and sign choices are jointly realizable. Choose $u,v$
even using density independently, and recover integers
$n=(v+u)/2,m=(v-u)/2$. Multiplying the single-table counts gives
the first and last answers. Exactly $L^2$ separate cells split in
two for the joint answer. Distinct reports must have distinct
states, and storing the report itself attains the bound.
\end{proof}

\begin{figure}[htbp]\centering\begin{tikzpicture}[font=\small,>=Stealth]
\fill[Pale] (1,1) rectangle (3,3);
\draw[step=1,Ink] (0,0) grid (3,3);
\foreach \x in {0,1,2}{
 \node[below=2pt] at (\x+.5,0) {$\x$};
 \node[left=2pt] at (0,\x+.5) {$\x$};
 \foreach \y in {0,1,2}{
  \ifnum\x>0
   \ifnum\y>0 \node[Sea] at (\x+.5,\y+.5) {$\boldsymbol{\pm}$};
   \else \node[Muted] at (\x+.5,\y+.5) {$1$};\fi
  \else \node[Muted] at (\x+.5,\y+.5) {$1$};\fi}}
\node[left,rotate=90,anchor=center] at (-.88,1.5) {Interval of $|z_v|$};
\node[below] at (1.5,-.47) {Interval of $|z_u|$};
\node[anchor=west] at (4.2,1.45){
\begin{tabular}{@{}lrrr@{}}\toprule
$L$& Separate&Joint&Oriented\\\midrule
1&4&5&9\\
\textcolor{Sea}{2}&\textcolor{Sea}{9}&\textcolor{Sea}{13}&\textcolor{Sea}{25}\\
3&16&25&49\\
5&36&61&121\\
10&121&221&441\\\bottomrule
\end{tabular}};
\end{tikzpicture}%
 \caption{For $L=2$, $r_2=7/24$ and $r_1=3/4$. Each axis in the
left diagram records one magnitude interval, in increasing order.
A shaded cell admits two relative signs. A 1 marks a cell
with just one joint report. The table compares the three counts.}\label{fig:reports}\end{figure}

\begin{corollary}[Unlimited comparisons]\label{cor:all}
The complete separate record determines exactly $(|u|,|v|)$.
The joint record determines $(n,m)$ up to simultaneous negation,
and the oriented one determines $(n,m)$.
\end{corollary}
\begin{proof}
Dense thresholds determine $|z_t|$, and equality of two magnitudes
implies $t=\pm t'$ by irrationality. Thus separate records allow
$(n,m),(m,n),(-n,-m),(-m,-n)$ with coincidences removed.
If $u,v$ are both nonzero, a threshold below both magnitudes
allows \eqref{eq:bit}. If either is zero only simultaneous negation
remains. With a named sense every nonzero sign is identified.
\end{proof}

\subsection{A finite witness and a finite certificate}
Any two distinct pairs of counts admit some finite oriented
comparison separating them. Can one certify with finitely many
such answers that a particular pair, even $(0,0)$, is the true one?
Here isolation means identifying one state among all the others.
Lemma~\ref{lem:iso} concerned a different object, a single split
on which two states disagree.

\begin{proposition}\label{prop:isolation}
With unbounded counts no finite transcript of oriented comparisons,
including an adaptive one, isolates a single pair.
\end{proposition}
\begin{proof}
All signs in the transcript are strict and so persist in open
neighbourhoods of the two phases modulo $\pi$, using
\eqref{eq:threshold}. Infinitely many even choices of $u,v$
fall there. They give the same replies along the entire chosen
branch of an adaptive procedure. Pairwise separation follows from
Corollary~\ref{cor:all}, since distinct tables differ at a finite
entry.
\end{proof}

For example $(0,0)$ and $(5,5)$ have the same oriented tables
through $L=4$, but $W_v(5)$ separates them. The example can be
checked by taking signs of the real parts of $(3+4i)^j$.
A known bound $|n|,|m|\le B$ changes the conclusion. For integer
$B\ge1$ choose $r_k<\min_{1\le j\le2B}|\tan(j\theta)|$.
Then $W_u(k)=W_v(k)=+1$ certifies $(0,0)$ within the bound.
Alternatively an exact zero test on each transverse component at
$k=0$ checks $\sin(u\theta)=\sin(v\theta)=0$, again sufficient by
irrationality. Each alternative specifies the extra information
responsible for the certificate.

\subsection{A report that must admit updates}
The distinction between stored answers and future behaviour is
the issue behind state minimization by continuations \cite{nerode}.
Here it already appears with one fixed pair of binary tests.
The rotation coding is related to the setting of \cite{rote}.

\begin{theorem}\label{th:update}
Suppose that after storage one can add signed circuits with a
persistent convention for their sense, and ask either $W_u(1)$
or $W_v(1)$ at any later time. Every exact updatable record must
distinguish all pairs $(n,m)\in\Z^2$. Storing these counts suffices.
\end{theorem}
\begin{proof}
The sequence
$w(t)=W_t(1)=\sgn(\cos^2(t\theta)-\sin^2\theta)$
has no nonzero integer period. Its positive set on the circle
modulo $\pi$ is one nonempty proper open arc. A period would
translate this arc into one agreeing with it on the dense orbit.
Distinct translates disagree on an open interval, and a single
proper arc is preserved only by the identity rotation. Irrationality
excludes a nonzero period. If two values of $u$ differ, some
common shift $j$ separates their $w$ answers, or their difference
would be a period. Send the arrow alone around $j$ more times.
The same argument applies to $v$. Equality of both coordinates
is equality of the count pairs, which can themselves be updated.
\end{proof}

\clearpage
\section{Conclusion}
The observer has come back to the same vertex. The arrow can
even agree with the carried frame exactly as it did at departure.
What changes in the common circuit is their relation to a branch
operation which can still be reproduced at that vertex. One
comparison witnesses that change. To say which object moved may
also require preserving the relation between the two experiments.
Which part of the history survives is specified by the operations
that can still be performed.

This gives two ways to overlook a distinction. A representation
may merge records which an admitted test can separate. Or the
list of tests may itself omit the comparison that would matter.
Theorem~\ref{th:reports} makes the second loss as small as one bit.
Proposition~\ref{prop:isolation} identifies a further limit on
inference. Even a separating family need not supply a finite
certificate for an individual history. These statements concern
different quantifiers, and improving storage addresses only the
first of the three problems.

The same qualification applies to the geometry. The wall table
recovers paths. An extra local requirement isolates four paired
directions. The comparison of composite samples decides whether
the identity of an axis survives cancellation. A separate route
through rational balances needs a repeatable unit to select the
step. The table records where the main choices enter.

\begin{center}
\small
\renewcommand{\arraystretch}{1.15}
\begin{tabular}{@{}>{\raggedright\arraybackslash}p{.42\linewidth}
                >{\raggedright\arraybackslash}p{.53\linewidth}@{}}
\toprule
\textbf{Information or operation retained} & \textbf{What it determines}\\
\midrule
All oriented edge witnesses &
Tree intervals and rooted implication. The origin may be changed
(Section~\ref{sec:walls}).\\[4pt]
Isolated local changes of question, with inverse pairing &
Four directions and a cube at each station.
The cubes cannot be joined with global isolation
(Theorem~\ref{th:cube}, Proposition~\ref{prop:glue}).\\[4pt]
Normalized edge readings and matching of transverse corners &
A unique transverse pairing and dimension at least three.
An axis contrast can still survive (Theorem~\ref{th:four}).\\[4pt]
Cancellation on opposite pairs in addition to the preceding tests &
The integral three-dimensional model, up to initial frame
(Theorem~\ref{th:local}).\\[4pt]
Free histories, cyclic symmetry, rank three over $\Q$, mutual
preservation and linear branch signs &
Four directions and a rational parameter $k\ge3$.
A reproducible additive unit selects $k=3$
(Theorems~\ref{th:k} and~\ref{th:unit}).\\[4pt]
A primitive sample unit and a chosen rational null ray &
An equivariant representative and a finite test of its
calibration. No such choice extends to the full real circle
(Theorem~\ref{th:scale}).\\[4pt]
Binary comparisons after return &
A finite window admits a finite report. Signed updates force
retention of both net counts even for a single-step query
(Theorems~\ref{th:reports} and~\ref{th:update}).\\
\bottomrule
\end{tabular}
\end{center}

At the beginning we asked what would let two observers recognize
the same distinction. In the tree experiment they can compare
two batches of four samples each and repeat the tests in a new
frame. In the return experiment they need to know which
sense of travel was shared by two trials. In both cases a claim
of identity includes a way of checking it. What can be forgotten
depends on which checks will still be possible.

\clearpage
\appendix
\section{Which hypotheses select four directions?}\label{app:rank}
We collect alternative assumptions here to make explicit which
parts of the reconstructions use logic, which use symmetry and
which use integer balances.

\subsection{Independent Boolean questions}
Suppose the directions at a branching station correspond bijectively
to all words of $d$ bits. A bijection preserving coordinatewise
betweenness is a signed permutation of the bits. Indeed compose
with bit flips to fix zero. The neighbours of zero are permuted,
and a word is determined by the neighbours in its interval from
zero. Undoing the flips proves the claim.

If one such bijection cycles through all directions, then $d=2$.
On a coordinate cycle of length $l$, after $l$ iterations we have
either identity or simultaneous negation on those coordinates.
Surjectivity of the projected orbit requires $2^l\le2l$, hence
$l=1$ or $2$. Two coordinate cycles cannot cover all combinations
because their simultaneous period is at most the least common
multiple of their projected periods, two or four. Branching leaves
a single cycle of length two, with one negation after renaming.

There is another route with no cyclic order given. Suppose a
transitive group preserves Boolean intervals and the inverse
pairing, and the stabilizer of one direction acts transitively on
all directions except that direction and its inverse. For $d\ge3$
both neighbours and non-neighbours remain after these exclusions.
They cannot be interchanged by an interval automorphism. Thus
$d=2$, and the inverse must be the diagonal vertex since otherwise
the remaining two vertices have different distances. Transitivity
on directed edges of the square gives all eight symmetries.
These arguments assume a full Boolean language from the outset.
Theorem~\ref{th:cube} instead identifies such bits on the local
questions from an isolation condition. The Boolean square of
departures and the tree star have different intervals.

\subsection{Balance and three stations}
In the cyclic setting of Section~\ref{sec:rational}, with the
strict linear sign probes but without assuming rank three or
\eqref{eq:mutual}, put $K=\langle U\rangle$ and
\[
 M_s(D)=\sum_{h\in K}h\,s^{-1}D.
\]
Here $s$ denotes also the translation of the root to $s$.
Say that the totals balance if for every integral batch difference
$D$ and station $s$ there are integers $a>0,b$ with
$aM_s(D)=bO$. Joint separation at a list of stations means that
the common kernel of their totals is zero.

\begin{proposition}
Rational rank three is equivalent to balance together with a
minimum of three jointly separating stations.
\end{proposition}
\begin{proof}
Balanced totals at $m$ separating stations embed $V_{\Q}$ in
$\Q^m$ by taking the coefficients of $O$. Lemma~\ref{lem:lower}
gives the converse bound on dimension. At rank three the cyclic
action is a fixed line and a rotation plane as in
Proposition~\ref{prop:rank}. Thus $M_o(D)=nH(D)O$ with rational
$H$ and $H(O)=1$. The translates $H\circ s^{-1}$ span an invariant
subspace containing $H$. By irreducibility on the plane a proper
such subspace could only be the line of $H$. In that case every
letter acts on it by the same scalar, as do the inverse letters.
The scalar is $\pm1$. The opposite probes sum to $2H$ and some
pair is positive at every world, forcing $+1$. This confines
the orbit to $H=1$, contradicting Lemma~\ref{lem:lower}.
Consequently three translates form a basis of the dual.
\end{proof}

For \eqref{eq:model} three examples after division by four are
$H,3H-8X,3H-8Y$. They are scalar totals. Three binary answers
would give at most eight outcomes.

\para{Obtaining a cycle from a finite group.}
Even if $K$ is only a finite group of renamings fixing $O$ and
transitive on at least four distinguishable neighbours, the
injection from three balanced totals gives rank at most three.
A plane or line containing a fixed nonzero vector allows at most
two orthogonal actions after averaging an inner product. Hence the
rank is three. Assume now that for each two distinct directions a
renaming $h$ carrying one to the other can be chosen with
\[
 \sum_{a\in K}aD=0,\quad hD=D\quad\Longrightarrow\quad D=0 .
\]
The kernel of the sum is the complementary plane, since any extra
common fixed dimension would again leave at most two actions.
An orientation-reversing plane action has a fixed line. Its rational
linear equations supply a nonzero integral batch difference after
clearing denominators. Thus the chosen maps are rotations. They
generate a transitive finite rotation group, whose generator cycles
through all directions.

\subsection{A two-step test and an eight-direction example}
Retain the hypotheses of Theorem~\ref{th:k} except that the space
has real dimension three with no rational rank bound. The
collinearity proof of Proposition~\ref{prop:rank} still forces
$4\mid n$. Write $\theta$ for the angle of $U$ in the invariant
plane, and use a unit of length in which $v$ has length one.
In the basis given by $O,v$ and the transverse quarter-turn of
$v$, mutual preservation gives $A=A_k$ as before. The height
argument along the straight ray gives $k>1$.

Write $S_0=\sum_{i=0}^{n-1}U^i$. The straight and adjacent
two-step increments after summing over orientations are
\begin{align*}
 C&=S_0(P_{AA}-O)=2n(k^2-1)O,\\
 D&=S_0(P_{A L_1}-O)=n(k^2-1)(1+\cos\theta)O .
\end{align*}
These follow by multiplying the first row of $A_k$ by the two
neighbour columns. Positive integer multiples balance precisely
when $2\cos\theta$ is rational, hence an integer. The order
argument of Proposition~\ref{prop:rank} leaves $n=4$, in which
case $2D=C$.

For $n=8$ take $\theta=\pi/4$, $k=7+4\sqrt2$,
$e_j=(\cos j\theta,\sin j\theta)$, and branch probes
$H-(k+1)e_j\cdot(X,Y)$. On $Q_k=1,H>0$ a nonpositive probe
forces angle strictly less than $\pi/8$ from its direction since
$\sqrt{(k-1)/(k+1)}=\cos(\pi/8)$. Hence the first-letter induction
of Theorem~\ref{th:k} applies. The axes indexed by zero and two
preserve one another's contrasts. For $T=AU^3$ multiplication gives
\[
 (T-I)^3=0,\qquad
 (T-I)^2O=(12+8\sqrt2,\,1+\sqrt2/2,\,\sqrt2/2).
\]
Thus a unit exists, yet $D/C=(2+\sqrt2)/4$ as a ratio of
coefficients. The rational rank is six. All entries are in
$\Q(\sqrt2)$, giving the upper bound. The root and an opposite
pair sum supply $1,k$ in height. Opposite differences give the
two coordinate axes, and sums and differences of diagonal
directions give their $\sqrt2$ multiples. This proves the
lower bound already on the root and its neighbours.

\clearpage
\section{Exact costs when a question is hidden}\label{app:cost}
Take a connected subtree of $m$ stations and retain the incident
edges, contracting each outside branch to a leaf. The resulting
tree has $2m+2$ leaves and $3m+1$ edges by the degree sum. Each
of its $6m+2$ oriented sides can be the unknown question $q$.
A probe chooses a world $x$ and learns $q(x)$. All worlds in a leaf
region give the same answer. A target judgement $h$ orients every
edge as in Proposition~\ref{prop:glue}, with two arrows out and
two in at each station. A positive leaf receives its arrow. There
are $m+1$ positive and $m+1$ negative leaves, since $m-1$ of the
$2m$ outgoing arrows are internal. Let $a$ count stations without
an incoming internal arrow and $b$ those without an outgoing
internal arrow. For $m=1$ both are one.

\begin{theorem}\label{th:cost}
The minimum worst-case numbers of probes are as follows.
\begin{center}\normalfont\small
\begin{tabular}{@{}ll@{}}\toprule
Task & Minimum\\\midrule
One specified $h$, fixed probes, linear formula & $2m+1$\\
One specified $h$, fixed probes, arbitrary decoder & $m+1+\min(a,b)$\\
One specified $h$, adaptive probes & $m+1$ for $m\ge2$, three for $m=1$\\
All later $h$, fixed or adaptive probes & $2m+1$\\\bottomrule
\end{tabular}
\end{center}
\end{theorem}

\begin{proof}
\emph{Linear formula.}
Complementary questions force total coefficient one. An exterior
leaf is itself a side, forcing coefficient one or zero according to
its sign. The four outgoing side questions at a station sum to
one off that station and zero there. Their target values sum to
two, so the station coefficient is $-1$. These coefficients work.
For a side $H_{uv}$ with $j$ internal stations, exactly
$j+h(H_{uv})$ positive leaves are on that side. For $j>0$ count
$2j$ outgoing arrows, remove $j-1$ internal ones and subtract the
possible exit towards $u$. For $j=0$ read the leaf directly. Hence
\[
 h(q)=\sum_{\ell\ {\rm positive}}q(x_\ell)-\sum_{s\ {\rm station}}q(s)
\]
for any representatives $x_\ell$. The forced support has size $2m+1$.

\emph{Fixed probes with arbitrary decoding.}
If a positive and a negative leaf are both omitted, their singleton
questions agree on all samples. Thus all leaves of one sign are
required. Suppose the positive ones are chosen. At each of the $a$
stations with no internal incoming edge the two incoming edges
come from negative leaves. If both leaves and the station are
missed, one outgoing branch and the complement of the other agree
on the samples but require opposite targets. These additional
regions are disjoint, giving $m+1+a$. Reversal gives $m+1+b$ in
the other case.

Conversely choose the positive leaves and those $a$ stations.
Every outgoing branch reaches a positive leaf by following arrows.
Each unprobed station also has an internal predecessor whose other
outgoing branch reaches a positive leaf. Thus at least three
branches at each unprobed station contain probes. Both sides of
each internal edge contain positive leaves. A constant zero answer
vector therefore comes only from an omitted negative leaf, and
constant one from a complement. Two different cuts with identical
nonconstant vectors must be nested, since disjoint or covering
sides cannot give such vectors. A station between nested cuts
would be unprobed with samples in at most two branches, a
contradiction. This proves sufficiency, also after reversal.

\pagebreak
\emph{Adaptive probes.}
An all-zero transcript of length $m$ leaves an unqueried leaf of
each sign. For $m=1$ two probes still cannot suffice. A fixed
two-bit decoder giving opposite answers on complementary inputs
can be completed to a self-dual Boolean function of two bits.
These four functions are projections and their negations. No
world or its negated evaluation selects two of the four outgoing
questions. For adaptive depth two, use the second probe of the
first-answer-zero branch also on the other branch, simulating the
complementary question and negating the output. This would give
a fixed pair. Three probes suffice by \eqref{eq:corner}.

Now $m\ge2$. Choose an internal sink, which has two positive
leaves. Reserve one for last and query all positive leaves in any
order respecting this reservation. By complementing the unknown
question and the eventual output if necessary we may assume the
first answer is zero. If all answers are zero, $h(q)=0$ since
each branch entered along its arrow contains a positive leaf.

Suppose the first one occurs at probe $j$. The convex hull of
the previous leaves lies on the zero side. The unknown edge lies
on the attachment path from that hull to the new leaf. Label
each edge one if its arrow follows this path, zero otherwise.
The required answer is the label of the unknown edge. Compress
consecutive equal labels into runs. Probes at boundaries of runs
locate the required run by binary search.

There remain $w=m+1-j$ probes. Every change from one to zero
has two arrows entering a station on the path. Its other two
branches each lead to an unqueried positive leaf. Such branches
at different changes are disjoint. The path ends in one, so
the number of runs is at most $2\lfloor w/2\rfloor+2\le2^w$
for $w\ge1$. When $w=0$, the other positive leaf at the sink and
a positive leaf elsewhere are already in the hull. The sink is
therefore in it and the attachment path has just one edge. This
proves the adaptive upper bound.

\emph{All future judgements.}
These judgements separate all oriented questions. Complementary
questions always disagree. On two distinct edges prescribe opposite
answers and orient the connecting path arbitrarily subject to
these choices. At most two edges per station are then oriented,
so the rule of two in and two out can be completed outwards.
Along an all-zero transcript fewer than $2m+1$ probes leave at
least two singleton leaf candidates. Conversely probe all but
one leaf. The omitted edge gives the two constant vectors. After
removing that leaf each remaining internal vertex has degree at
least three. Every remaining edge has a sampled leaf on each side,
and a side branch between any two nested edges separates their
leaf partitions. Hence all oriented questions are identified.
\end{proof}

For two adjacent stations the four costs in table order are
$5,4,3,5$. There are fourteen possible hidden questions and
eighteen permitted future judgements. Counts of states, judgements
and probes measure three different aspects of a faithful
implementation.

\Credits
\end{document}